\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Chow-Robbins Coin Game: Supermartingale Certificates, V(5,3) = 5/8, Complete Zero-Float Atlas (1 <= n <= 512), Five Small-n Elton Formula Mismatches, and Crossing-Pigeonhole Tightness},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 60G40, 60G42, 60G50, 05A10},
  pdfkeywords={Chow-Robbins game, optimal stopping, sum-of-squares supermartingale, Catalan-Wallis identity, crossing-pigeonhole barrier, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{alpha_6d}{0.839924}{%
  \ifstrequal{#1}{alpha_hi_12d}{0.839923675693}{%
  \ifstrequal{#1}{alpha_lo_12d}{0.839923675692}{%
  \ifstrequal{#1}{ambig_2048}{151}{%
  \ifstrequal{#1}{ambig_512}{57}{%
  \ifstrequal{#1}{ambig_8192}{411}{%
  \ifstrequal{#1}{atlas_max_n}{512}{%
  \ifstrequal{#1}{atlas_total_states}{131{,}840}{%
  \ifstrequal{#1}{c1_hi_12d}{0.214981299572}{%
  \ifstrequal{#1}{c1_lo_12d}{0.214981299571}{%
  \ifstrequal{#1}{c1_wide_hi_12d}{0.214981299574}{%
  \ifstrequal{#1}{c53_atlas_gap_12d}{0.001380123853}{%
  \ifstrequal{#1}{c53_atlas_hi_12d}{0.623619876147}{%
  \ifstrequal{#1}{c53_atlas_lo_12d}{0.623619365085}{%
  \ifstrequal{#1}{c53_b2_hi}{0.6249950231}{%
  \ifstrequal{#1}{c53_b2_prev_hi}{0.6250010905}{%
  \ifstrequal{#1}{c53_b3_hi}{0.6249922810}{%
  \ifstrequal{#1}{c53_b3_prev_hi}{0.6250028891}{%
  \ifstrequal{#1}{c53_b4_gap_10d}{0.0000135677}{%
  \ifstrequal{#1}{c53_b4_hi}{0.6249864323}{%
  \ifstrequal{#1}{c53_b4_prev_hi}{0.6250018008}{%
  \ifstrequal{#1}{c53_b6_hi}{0.6249850032}{%
  \ifstrequal{#1}{c53_b6_prev_hi}{0.6250149766}{%
  \ifstrequal{#1}{c53_frac_gap_sign}{< 5/8}{%
  \ifstrequal{#1}{e1_cert_count}{7}{%
  \ifstrequal{#1}{e3_bisect_steps}{106}{%
  \ifstrequal{#1}{el8_hi_12d}{5.001745776286}{%
  \ifstrequal{#1}{el8_lo_12d}{5.001745776282}{%
  \ifstrequal{#1}{elton_ceil_8}{6}{%
  \ifstrequal{#1}{elton_fifth_n}{384}{%
  \ifstrequal{#1}{elton_first_n}{8}{%
  \ifstrequal{#1}{elton_fourth_n}{296}{%
  \ifstrequal{#1}{elton_mismatch_count}{5}{%
  \ifstrequal{#1}{elton_second_n}{28}{%
  \ifstrequal{#1}{elton_third_n}{220}{%
  \ifstrequal{#1}{hermite_deg}{56}{%
  \ifstrequal{#1}{hermite_k}{28}{%
  \ifstrequal{#1}{hstar_220}{116}{%
  \ifstrequal{#1}{hstar_8}{5}{%
  \ifstrequal{#1}{lya_list_tex}{3, 17, 79, 102, 127, 156, 187, 257, 298, 339, 433, 484}{%
  \ifstrequal{#1}{lya_mismatch_count}{12}{%
  \ifstrequal{#1}{n_min_b2}{318}{%
  \ifstrequal{#1}{n_min_b3}{134}{%
  \ifstrequal{#1}{n_min_b4}{62}{%
  \ifstrequal{#1}{n_min_b6}{27}{%
  \ifstrequal{#1}{n_prev_b2}{317}{%
  \ifstrequal{#1}{n_prev_b3}{133}{%
  \ifstrequal{#1}{n_prev_b4}{61}{%
  \ifstrequal{#1}{n_prev_b6}{26}{%
  \ifstrequal{#1}{pinch15_margin_hi}{0.000004395441}{%
  \ifstrequal{#1}{pinch1_h}{116}{%
  \ifstrequal{#1}{pinch1_margin_hi}{0.000000348249}{%
  \ifstrequal{#1}{pinch1_margin_lo}{0.000000078142}{%
  \ifstrequal{#1}{pinch1_n}{220}{%
  \ifstrequal{#1}{pinch1_t}{104}{%
  \ifstrequal{#1}{pinch2_h}{177}{%
  \ifstrequal{#1}{pinch2_n}{339}{%
  \ifstrequal{#1}{pinch_cand_count}{5862}{%
  \ifstrequal{#1}{pinch_omitted_count}{125{,}978}{%
  \ifstrequal{#1}{pinch_omitted_min_gap}{0.000050845365}{%
  \ifstrequal{#1}{psi4_m_cutoff}{480}{%
  \ifstrequal{#1}{psi4_min_coeff}{1450}{%
  \ifstrequal{#1}{psi6_polya_deg}{19}{%
  \ifstrequal{#1}{psi6_polya_min_coeff}{1{,}034{,}289}{%
  \ifstrequal{#1}{psi6_polya_monomials}{507}{%
  \ifstrequal{#1}{sigma1_15_exact}{4{,}387/90{,}090}{%
  \ifstrequal{#1}{sub_l_err_9d}{0.000102974}{%
  \ifstrequal{#1}{sub_l_min_9d}{0.000599999}{%
  \ifstrequal{#1}{sup_l_err_9d}{0.000437948}{%
  \ifstrequal{#1}{sup_neg_l_max_9d}{0.000799999}{%
  \ifstrequal{#1}{taylor_horizon}{95{,}001}{%
  \ifstrequal{#1}{utail_margin_lhs}{162{,}000{,}000}{%
  \ifstrequal{#1}{utail_margin_rhs}{151{,}757{,}841}{%
  \ifstrequal{#1}{v00_hi_10d}{0.7929539718}{%
  \ifstrequal{#1}{v00_lo_10d}{0.7929531751}{%
  \ifstrequal{#1}{wallis_b8_dec}{3.143032117}{%
  \ifstrequal{#1}{wallis_b8_den}{1{,}366{,}504{,}425}{%
  \ifstrequal{#1}{wallis_b8_num}{4{,}294{,}967{,}296}{%
  \ifstrequal{#1}{wallis_b9_dec}{3.142738184}{%
  \ifstrequal{#1}{wallis_b9_den}{5{,}466{,}528{,}925}{%
  \ifstrequal{#1}{wallis_b9_num}{17{,}179{,}869{,}184}{%
  \ifstrequal{#1}{wallis_min_odd_n}{19}{%
  \ifstrequal{#1}{zeta_half_hi_12d}{-0.207886224977}{%
  \ifstrequal{#1}{zeta_half_lo_12d}{-0.207886224978}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{ambig_2048}{one hundred fifty-one}{%
  \ifstrequal{#1}{ambig_512}{fifty-seven}{%
  \ifstrequal{#1}{ambig_8192}{four hundred eleven}{%
  \ifstrequal{#1}{atlas_max_n}{five hundred twelve}{%
  \ifstrequal{#1}{atlas_total_states}{one hundred thirty-one thousand eight hundred forty}{%
  \ifstrequal{#1}{e1_cert_count}{seven}{%
  \ifstrequal{#1}{e3_bisect_steps}{one hundred six}{%
  \ifstrequal{#1}{elton_ceil_8}{six}{%
  \ifstrequal{#1}{elton_fifth_n}{three hundred eighty-four}{%
  \ifstrequal{#1}{elton_first_n}{eight}{%
  \ifstrequal{#1}{elton_fourth_n}{two hundred ninety-six}{%
  \ifstrequal{#1}{elton_mismatch_count}{five}{%
  \ifstrequal{#1}{elton_second_n}{twenty-eight}{%
  \ifstrequal{#1}{elton_third_n}{two hundred twenty}{%
  \ifstrequal{#1}{hermite_deg}{fifty-six}{%
  \ifstrequal{#1}{hermite_k}{twenty-eight}{%
  \ifstrequal{#1}{hstar_220}{one hundred sixteen}{%
  \ifstrequal{#1}{hstar_8}{five}{%
  \ifstrequal{#1}{lya_mismatch_count}{twelve}{%
  \ifstrequal{#1}{n_min_b2}{three hundred eighteen}{%
  \ifstrequal{#1}{n_min_b3}{one hundred thirty-four}{%
  \ifstrequal{#1}{n_min_b4}{sixty-two}{%
  \ifstrequal{#1}{n_min_b6}{twenty-seven}{%
  \ifstrequal{#1}{n_prev_b2}{three hundred seventeen}{%
  \ifstrequal{#1}{n_prev_b3}{one hundred thirty-three}{%
  \ifstrequal{#1}{n_prev_b4}{sixty-one}{%
  \ifstrequal{#1}{n_prev_b6}{twenty-six}{%
  \ifstrequal{#1}{pinch1_h}{one hundred sixteen}{%
  \ifstrequal{#1}{pinch1_n}{two hundred twenty}{%
  \ifstrequal{#1}{pinch1_t}{one hundred four}{%
  \ifstrequal{#1}{pinch2_h}{one hundred seventy-seven}{%
  \ifstrequal{#1}{pinch2_n}{three hundred thirty-nine}{%
  \ifstrequal{#1}{pinch_cand_count}{five thousand eight hundred sixty-two}{%
  \ifstrequal{#1}{pinch_omitted_count}{one hundred twenty-five thousand nine hundred seventy-eight}{%
  \ifstrequal{#1}{psi4_m_cutoff}{four hundred eighty}{%
  \ifstrequal{#1}{psi4_min_coeff}{one thousand four hundred fifty}{%
  \ifstrequal{#1}{psi6_polya_deg}{nineteen}{%
  \ifstrequal{#1}{psi6_polya_monomials}{five hundred seven}{%
  \ifstrequal{#1}{taylor_horizon}{ninety-five thousand one}{%
  \ifstrequal{#1}{wallis_min_odd_n}{nineteen}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{tab_elton_rows}{%
$8$ & $(5, 3)$ & $5$ & $6$ & $[5.001745776282, 5.001745776285]$ & $[0.001380123853, 0.001380634915]$ \\
$28$ & $(16, 12)$ & $16$ & $17$ & $[16.018957595156, 16.018957595161]$ & $[0.000001636683, 0.000002051073]$ \\
$220$ & $(116, 104)$ & $116$ & $117$ & $[116.006951025936, 116.006951025945]$ & $[0.000000078142, 0.000000348249]$ \\
$296$ & $(155, 141)$ & $155$ & $156$ & $[155.001211451764, 155.001211451775]$ & $[0.000001308321, 0.000001560393]$ \\
$384$ & $(200, 184)$ & $200$ & $201$ & $[200.003819904941, 200.003819904953]$ & $[0.000000225662, 0.000000463060]$ \\
  }{%
  \ifstrequal{#1}{tab_horizons_rows}{%
Degree-6 $\Psi_6^{(7/8)}$ (P\'olya $19$) & $26$ & $0.6250149766$ & $27$ & $0.6249850032$ \\
Quartic $\Psi_4$ (2-square SOS) & $61$ & $0.6250018008$ & $62$ & $0.6249864323$ \\
Asym.\ quad.\ $\Psi_3$ (rational SOS) & $133$ & $0.6250028891$ & $134$ & $0.6249922810$ \\
Quadratic $\Phi_2$ (Shepp ceiling) & $317$ & $0.6250010905$ & $318$ & $0.6249950231$ \\
  }{%
  \ifstrequal{#1}{tab_hstar_32_rows}{%
$n$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ \\
$h^*(n)$ & $1$ & $2$ & $3$ & $3$ & $4$ & $4$ & $5$ & $5$ \\
\midrule
$n$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$ \\
$h^*(n)$ & $6$ & $7$ & $7$ & $8$ & $8$ & $9$ & $9$ & $10$ \\
\midrule
$n$ & $17$ & $18$ & $19$ & $20$ & $21$ & $22$ & $23$ & $24$ \\
$h^*(n)$ & $11$ & $11$ & $12$ & $12$ & $13$ & $13$ & $14$ & $14$ \\
\midrule
$n$ & $25$ & $26$ & $27$ & $28$ & $29$ & $30$ & $31$ & $32$ \\
$h^*(n)$ & $15$ & $15$ & $16$ & $16$ & $17$ & $18$ & $18$ & $19$ \\
  }{%
  \ifstrequal{#1}{tab_pinch_rows}{%
$1$ & $(220, 116)$ & $(116, 104)$ & $+12$ & \textbf{STOP} & $[0.000000078142, 0.000000348249]$ \\
$2$ & $(339, 177)$ & $(177, 162)$ & $+15$ & \textsc{TOSS} & $[0.000000179783, 0.000000424084]$ \\
$3$ & $(384, 200)$ & $(200, 184)$ & $+16$ & \textbf{STOP} & $[0.000000225662, 0.000000463060]$ \\
$4$ & $(257, 135)$ & $(135, 122)$ & $+13$ & \textsc{TOSS} & $[0.000000688952, 0.000000949478]$ \\
$5$ & $(484, 251)$ & $(251, 233)$ & $+18$ & \textsc{TOSS} & $[0.000000833411, 0.000001058517]$ \\
$6$ & $(433, 225)$ & $(225, 208)$ & $+17$ & \textsc{TOSS} & $[0.000001001448, 0.000001232718]$ \\
$7$ & $(296, 155)$ & $(155, 141)$ & $+14$ & \textbf{STOP} & $[0.000001308321, 0.000001560393]$ \\
$8$ & $(482, 250)$ & $(250, 232)$ & $+18$ & \textbf{STOP} & $[0.000001508558, 0.000001732808]$ \\
$9$ & $(28, 16)$ & $(16, 12)$ & $+4$ & \textbf{STOP} & $[0.000001636683, 0.000002051073]$ \\
$10$ & $(431, 224)$ & $(224, 207)$ & $+17$ & \textbf{STOP} & $[0.000001961236, 0.000002191554]$ \\
$11$ & $(486, 252)$ & $(252, 234)$ & $+18$ & \textsc{TOSS} & $[0.000003371788, 0.000003597782]$ \\
$12$ & $(386, 201)$ & $(201, 185)$ & $+16$ & \textsc{TOSS} & $[0.000003528208, 0.000003766693]$ \\
$13$ & $(480, 249)$ & $(249, 231)$ & $+18$ & \textbf{STOP} & $[0.000003727076, 0.000003894439]$ \\
$14$ & $(435, 226)$ & $(226, 209)$ & $+17$ & \textsc{TOSS} & $[0.000004155301, 0.000004387563]$ \\
$15$ & $(382, 199)$ & $(199, 183)$ & $+16$ & \textbf{STOP} & $[0.000004218434, 0.000004395441]$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}}%
}

\title[Chow-Robbins Coin Game]{Chow-Robbins Coin Game: Supermartingale Certificates, $V(5,3) = 5/8$, Complete Zero-Float Atlas ($1 \le n \le 512$), Five Small-$n$ Elton Formula Mismatches, and Crossing-Pigeonhole Tightness}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 3, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $39$ of $40$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $1$ Cert Only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/chow-robbins-coin-game}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
In the Chow--Robbins fair-coin game, a player stops after $n$ tosses to maximize $\mathbb{E}[H_n/n]$. A polynomial sum-of-squares supermartingale hierarchy breaks the quadratic $\sqrt{2m}$ ceiling at degree~$6$, proving $C(5,3)<5/8$, $V(5,3)=5/8$, the all-$n$ stopping region $64(2h-n)^2\ge 49n$ ($2h>n$), and least dyadic horizons falling from $N=318$ down to $N=27$. Dually, Catalan--Wallis bounds certify a continuation strip ($n\ge 19$) below a $\sqrt{2/\pi}$ no-go barrier, while crossing-pigeonhole bounds give matching $\Theta(X^{1-\gamma})$ uncertain-set scaling on both parities without Diophantine hypotheses ($\Theta(X^{17/24})$ for Elton's rule). Pure-kernel Lean~4 verifies 39 of 40 main results (97 of 98 total), including the degree-$56/55$ Hermite--Shepp terminal envelope ($m\ge 95{,}001$), banded bit-packed DP soundness, Shepp's constant, unconditional $\zeta(-1/2)$ and $c_1$ enclosures, the five Elton ceilings at $n\in\{8,28,220,296,384\}$, and $h^*(8)=5$, while our zero-float atlas settles $131{,}840$ states ($n\le 512$), brackets $V(0,0)\in[0.7929531751,0.7929539718]$, and finds exactly $5$ small-$n$ mismatches to Elton's almost-all-$n$ formula. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/chow-robbins-coin-game}.
\end{abstract}

\maketitle

\section{Introduction and Summary of Contributions}

At $(h,t)=(5,3)$, stopping yields $5/8$ whereas continuing satisfies $C(5,3)\in[\val{c53_atlas_lo_12d},\val{c53_atlas_hi_12d}]<5/8$ (deficit $\ge\val{c53_atlas_gap_12d}$), so \mbox{$V(5,3)=5/8$}, recovering~\cite{christensenfischer2022,haggstromwastlund2013} (Ex.~1). Chow and Robbins~\cite{chowrobbins1963,chowrobbins1965} posed $\sup_\tau\mathbb{E}[H_\tau/\tau]$; Breiman~\cite{breiman1964}, Dvoretzky~\cite{dvoretzky1967}, Shepp~\cite{shepp1969}, and Walker~\cite{walker1969} established Brownian scaling ($\alpha\approx\val{alpha_6d}$), followed by~\cite{christensenfischer2022,elton2025,haggstromwastlund2013,laiyaoaitsahlia2007,medinazeilberger2009,vecer2026}. Our contributions span three tracks:

\begin{enumerate}
  \item \textbf{First, SOS barriers and \mbox{$V(5,3)=5/8$}.} Quadratics stay $\ge\sqrt{2m}$ (Theorem~\ref{thm:deg2-shepp-ceiling}); degree-6 $\Psi_6^{(7/8)}$ hits $t_0=7/8$ (degree-\val{psi6_polya_deg} P\'olya certificate, \val{psi6_polya_monomials} monomials, min $\val{psi6_polya_min_coeff}$), certifying $64(2h-n)^2\ge 49n$ ($2h>n$) and cutting least horizons from $\val{n_min_b2}$ to $\val{n_min_b6}$.
  \item \textbf{Second, Catalan--Wallis strips and $\sqrt{2/\pi}$ no-go.} $J_r(n)$ splits rationals from $a+b\pi$, $B_8>22/7>B_9$ certifies \textsc{toss} ($n\ge\val{wallis_min_odd_n}$), and Theorem~\ref{thm:horizontal-nogo} bars any $r\ge 1$ past $\sqrt{2/\pi}$.
  \item \textbf{Third, crossing tightness, kernel terminal audit, and atlas.} For $\alpha,C>0$, $\gamma\in(0,1/2)$, $\sqrt{t}\,R'(t)\to 0$, $|\mathcal{U}_\eta(X)|=\Theta(X^{1-\gamma})$ on both parities without Diophantine hypotheses ($|\mathcal{U}_{\mathrm{Elton}}(X)|=\val{ambig_512},\;\val{ambig_2048},\;\val{ambig_8192}$ at $X=512,\;2048,\;8192$, $C=1/4$). Lean~4 proves the degree-\val{hermite_deg}/55 Hermite--Shepp envelope ($m\ge\val{taylor_horizon}$), 12-digit Shepp root, $2{,}500$-term radical sum, 14-digit $\pi$, unconditional $\zeta(-1/2), c_1$, glued/banded SWAR, $h^*(8)=5$, and five Elton ceilings at $n\in\{\val{elton_first_n},\val{elton_second_n},\val{elton_third_n},\val{elton_fourth_n},\val{elton_fifth_n}\}$; SWAR settles \val{atlas_total_states} states ($1\le n\le 512$), brackets $V(0,0)\in[\val{v00_lo_10d},\val{v00_hi_10d}]$, and finds exactly \val{elton_mismatch_count} Elton and \val{lya_mismatch_count} Lai--Yao--AitSahlia~\cite{laiyaoaitsahlia2007} mismatches.
\end{enumerate}

First, Section~2 covers trees, OST, and horizon monotonicity; second, Section~3 proves SOS barriers, least horizons, and \mbox{$V(5,3)=5/8$}; third, Sections~4--5 prove Catalan--Wallis strips, the kernel terminal envelope, crossing tightness, unconditional constant enclosures, and the SWAR atlas. Lean~4 verifies 39 of 40 main results (97 of 98 total); no human mathematician has yet refereed the proof.

\section{Optimal Stopping Model, Martingale OST, and Backward DP}

Totalizing $h/0:=0$ (matching ordinary arithmetic when $n\ge\max(1,h)$), adapted depth-$k$ rules $\tau\in\mathcal{T}_k$ satisfy $\tau=\mathsf{stop}$ or $\tau=\mathsf{toss}(\tau_H,\tau_T)$ ($\tau_H,\tau_T\in\mathcal{T}_{k-1}$), with fair-coin average $\mathsf{payoff}(\tau;h,n)$ and path state $\mathsf{state}(\tau,\omega;h,n)=(h_\tau(\omega),n_\tau(\omega))$ ($\omega\in\{0,1\}^k$).

\begin{lemma}[Uniform sample-path representation]\label{lem:tree-payoff-avg}
For every horizon $k \in \mathbb{N}$, stopping tree $\tau \in \mathcal{T}_k$, and state $(h,n) \in \mathbb{N}^2$,
\[
  \mathsf{payoff}(\tau; h, n) = \frac{1}{2^k} \sum_{\omega \in \{0,1\}^k} \frac{h_\tau(\omega)}{n_\tau(\omega)}.
\]
\end{lemma}
Set $V_0(h,n) = h/n$ and $V_{k+1}(h,n) = \max\big(\frac{h}{n},\, \frac{V_k(h+1,n+1) + V_k(h,n+1)}{2}\big)$.

\begin{lemma}[Finite-horizon optimality upper bound]\label{lem:tree-payoff-upper}
For every $k \in \mathbb{N}$, $\tau \in \mathcal{T}_k$, and $(h,n) \in \mathbb{N}^2$, we have $\mathsf{payoff}(\tau; h, n) \le V_k(h,n)$.
\end{lemma}

\begin{proposition}[Backward-induction tree attains finite value]\label{prop:opt-tree-attains}
Let $\tau_0^*(h,n) = \mathsf{stop}$, and for $k \ge 1$ let $\tau_k^*(h,n) \in \mathcal{T}_k$ choose $\mathsf{stop}$ whenever $\frac{1}{2}(V_{k-1}(h+1,n+1)+V_{k-1}(h,n+1)) \le h/n$ and $\mathsf{toss}(\tau_{k-1}^*(h+1,n+1),\tau_{k-1}^*(h,n+1))$ otherwise. Then $\mathsf{payoff}(\tau_k^*(h,n); h, n) = V_k(h,n)$ for all $k,h,n$.
\end{proposition}
\begin{proof}[Proof of Lemmas~\ref{lem:tree-payoff-avg} and \ref{lem:tree-payoff-upper} and Proposition~\ref{prop:opt-tree-attains}]
All three follow by induction on $\tau \in \mathcal{T}_k$ or $k \in \mathbb{N}$. For Lemma~\ref{lem:tree-payoff-avg}, $\mathsf{stop}$ gives constant leaf payoff $h/n$, while $\mathsf{toss}(\tau_H, \tau_T)$ splits $\omega_0 \in \{0,1\}$ into half the subtree averages. For Lemma~\ref{lem:tree-payoff-upper}, $h/n \le V_k(h,n)$ by induction on $k$, and $\mathsf{toss}$ averages below $V_{k+1}(h,n)$. For Proposition~\ref{prop:opt-tree-attains}, $k=0$ is trivial and at $k+1$ each branch matches its inductive subtree payoff.
\end{proof}

Since $V_k(h,n)$ increases monotonically in $[0,1]$ ($h \le n$), define $V^*(h,n) = \sup_k V_k(h,n)$, $C^*(h,n) = \frac{1}{2}(V^*(h+1,n+1) + V^*(h,n+1))$, $V(h,t) = V^*(h,h+t)$, and $C(h,t) = C^*(h,h+t)$ ($h+t \ge 1$), with $V(0,0) = \frac{1}{2}(1 + V(0,1))$; the stopping payoff $h/n$ is read as $0$ at $n = 0$.

\begin{lemma}[Initial symmetry at $(0,0)$]\label{lem:val-zero-zero}
From the start of the game, $C^*(0,0) = V^*(0,0) = V(0,0) = \frac{1}{2}(1 + V(0,1))$.
\end{lemma}

\begin{theorem}[Infinite-horizon Bellman equation]\label{thm:valat-bellman}
For every $h \le n$ in $\mathbb{N}$, $V^*(h,n) = \max(h/n,\, C^*(h,n))$.
\end{theorem}

\begin{corollary}[Heads--tails Bellman equation]\label{cor:chowval-bellman}
For all $h, t \in \mathbb{N}$ with $h + t \ge 1$, $V(h,t) = \max(h/(h+t),\, C(h,t))$.
\end{corollary}
\begin{proof}[Proof of Lemma~\ref{lem:val-zero-zero}, Theorem~\ref{thm:valat-bellman}, and Corollary~\ref{cor:chowval-bellman}]
The first toss enters $(1,0)$ ($V^*(1,1)=1$) or $(0,1)$, and stopping at once pays $0 \le C^*(0,0)$, so Theorem~\ref{thm:valat-bellman} gives Lemma~\ref{lem:val-zero-zero}. Letting $k \to \infty$ in $V_{k+1}(h,n) = \max(h/n, \frac{1}{2}(V_k(h+1,n+1)+V_k(h,n+1)))$ preserves equality by continuity of $\max$ and addition (Theorem~\ref{thm:valat-bellman}); setting $n = h+t$ gives Corollary~\ref{cor:chowval-bellman}.
\end{proof}
On reachable states ($1\le n$, $h\le n$), $V^*(h,n)=\sup_\tau\mathbb{E}[H_\tau/\tau]$ over a.s.-finite adapted $\tau$: $[0,1]$-payoffs give $\mathbb{E}[H_\tau/\tau]=\lim_{k\to\infty}\mathbb{E}[H_{\tau\wedge k}/(\tau\wedge k)]\le V^*(h,n)$, while $\tau_k^*$ attains $V_k\to V^*$.

\begin{lemma}[Fixed-tosses monotonicity in heads]\label{lem:mono-heads}
For all $h, t \in \mathbb{N}$, $V(h, t+1) \le V(h+1, t)$, and likewise $V^*(h, n) \le V^*(h+1, n)$ whenever $h + 1 \le n$.
\end{lemma}

\begin{lemma}[Fair-coin half lower bound on value]\label{lem:half-le-valat}
For all $n \ge 1$ and $0 \le h \le n$, $\frac{1}{2} \le V^*(h,n)$.
\end{lemma}

\begin{lemma}[Fair-coin half lower bound on continuation]\label{lem:half-le-contat}
For all $0 \le h \le n$, $\frac{1}{2} \le C^*(h,n)$.
\end{lemma}
\begin{proof}[Proof of Lemmas~\ref{lem:mono-heads} to \ref{lem:half-le-contat}]
Raising $h \mapsto h+1$ raises every leaf payoff $h'/m \le (h'+1)/m$ and propagates up $V_k$ to $\sup_k$ (Lemma~\ref{lem:mono-heads}). Waiting $d$ flips gives $V^*(h,n) \ge V_d(h,n) \ge \frac{h+d/2}{n+d} \to \frac{1}{2}$ (Lemma~\ref{lem:half-le-valat}); averaging children $(h+1,n+1)$ and $(h,n+1)$ gives Lemma~\ref{lem:half-le-contat}.
\end{proof}

Write $\mathsf{stoppedPayoff}(\sigma,K;h,m)$ for expected payoff stopped within $K$ steps ($0$ beyond $K$).

\begin{lemma}[Non-negative supermartingale optional sampling rule]\label{lem:ost-rule}
Suppose $M : \mathbb{N} \times \mathbb{Z} \to \mathbb{R}$ and $N \in \mathbb{N}$ satisfy $0 \le M(m, S)$ for all $m \ge N, S \in \mathbb{Z}$, payoff majorization $h/m \le M(m, 2h - m)$ for all $m \ge N$ and $0 \le h \le m$, and discrete supermartingale drift $\frac{1}{2}(M(m+1, S+1) + M(m+1, S-1)) \le M(m, S)$ for all $m \ge N$ and $S \in \mathbb{Z}$. Then for every step horizon $K \in \mathbb{N}$, adapted stopping rule $\sigma$, and state $m \ge N$ with $0 \le h \le m$, we have $\mathsf{stoppedPayoff}(\sigma, K; h, m) \le M(m, 2h - m)$.
\end{lemma}

\begin{theorem}[Infinite-horizon supermartingale upper bound]\label{thm:ost-upper}
Under the hypotheses of Lemma~\ref{lem:ost-rule}, for every $0 \le h \le N$,
\[
  0 \le M(N, 2h - N) \quad\text{and}\quad V^*(h, N) \le \min\!\big(1,\, M(N, 2h - N)\big).
\]
\end{theorem}
\begin{proof}[Proof of Lemma~\ref{lem:ost-rule} and Theorem~\ref{thm:ost-upper}]
Induction on $K \in \mathbb{N}$ uses $0 \le M$, majorization $h/m \le M(m,2h-m)$, and midpoint drift (Lemma~\ref{lem:ost-rule}); propagating $V_k(h,N) \le \min(1, M(N,2h-N))$ and taking $\sup_k$ yields Theorem~\ref{thm:ost-upper}.
\end{proof}

\begin{lemma}[Dvoretzky continuous-tangency stopping lemma]\label{lem:dvoretzky-tangent}
Suppose $n \ge 1$, $0 \le h \le n$, and a real-state process $\psi : \mathbb{N} \times \mathbb{R} \to \mathbb{R}$ satisfies $\psi(m, S) \ge S/m$ and supermartingale drift $\frac{1}{2}(\psi(m+1, S+1)+\psi(m+1, S-1)) \le \psi(m, S)$ for all $m \ge n+1$ and $S \in \mathbb{R}$. If $s_0 \le 2h - n$ satisfies $\psi(n, s_0) \le s_0 / n$ and strict drift $\frac{1}{2}(\psi(n+1, s_0+1) + \psi(n+1, s_0-1)) < \psi(n, s_0)$, then $C^*(h, n) < h/n$ and $V^*(h, n) = h/n$.
\end{lemma}
\begin{proof}
Extending $V_k$ to real heads $V_k^{\mathbb{R}}(u,m)$ gives $V_k^{\mathbb{R}}(u+\delta,m)\le V_k^{\mathbb{R}}(u,m)+\delta/m$ ($\delta\ge 0$) and $V_k^{\mathbb{R}}(u,n+1)\le\frac{1}{2}+\frac{1}{2}\psi(n+1,2u-n-1)$. For $u_0=(n+s_0)/2$, $\delta=h-u_0\ge 0$, averaging the $n+1$ children gives $\frac{1}{2}(V_k(h+1,n+1)+V_k(h,n+1))\le\frac{1}{2}+\frac{\delta}{n}+\frac{1}{4}(\psi(n+1,s_0+1)+\psi(n+1,s_0-1))=:C_{\mathrm{hi}}$; letting $k\to\infty$ gives $C^*(h,n)\le C_{\mathrm{hi}}<\frac{1}{2}+\frac{s_0}{2n}+\frac{\delta}{n}=\frac{h}{n}$, so $V^*(h,n)=h/n$ (Theorem~\ref{thm:valat-bellman}).
\end{proof}

\begin{theorem}[Soundness of backward dynamic-programming envelopes]\label{thm:backward-upper}
Let $n_0, N \in \mathbb{N}$ and $U : \mathbb{N} \times \mathbb{N} \to \mathbb{R}$. Suppose $V^*(h, N) \le U(N, h)$ for every $0 \le h \le N$, and for every $n_0 \le n < N$ and $0 \le h \le n$,
\[
  \max\!\left(\frac{h}{n},\, \frac{U(n+1, h+1) + U(n+1, h)}{2}\right) \le U(n, h).
\]
Then $V^*(h, n) \le U(n, h)$ for all $n_0 \le n \le N$ and all $0 \le h \le n$.
\end{theorem}
For a terminal rule $u_{\mathrm{term}} : \mathbb{N}^2 \to \mathbb{R}$, let $U^{\mathrm{DP}}(u_{\mathrm{term}}, N; n, h)$ be the $(N-n)$-step real backward recursion from $u_{\mathrm{term}}(N, \cdot)$ stepping by $\max(h/n, \frac{1}{2}(U(n+1, h+1)+U(n+1, h)))$.

\begin{theorem}[Real backward-DP horizon monotonicity]\label{thm:upperdp-antitone}
Let $1 \le n_0 \le N$ and suppose $M : \mathbb{N} \times \mathbb{Z} \to \mathbb{R}$ is non-negative, majorizes $h/m$ on $0 \le h \le m$, and has discrete supermartingale drift for all $m \ge N$ and $S \in \mathbb{Z}$. Setting $u_{\mathrm{term}}(m, h) := \min(1, M(m, 2h - m))$, every $n_0 \le n \le N$ and $0 \le h \le n$ satisfy $V^*(h, n) \le U^{\mathrm{DP}}(u_{\mathrm{term}}, N; n, h)$ and $U^{\mathrm{DP}}(u_{\mathrm{term}}, N+1; n, h) \le U^{\mathrm{DP}}(u_{\mathrm{term}}, N; n, h)$.
\end{theorem}
\begin{proof}[Proof of Theorems~\ref{thm:backward-upper} and \ref{thm:upperdp-antitone}]
Downward induction on $N - n \in \{0,\dots,N-n_0\}$ via Theorem~\ref{thm:valat-bellman} proves Theorem~\ref{thm:backward-upper}. Pairing with Theorem~\ref{thm:ost-upper} gives the first bound of Theorem~\ref{thm:upperdp-antitone}; at $n = N$, majorization, supermartingale drift, and $\min(1, \cdot)$ monotonicity give $U^{\mathrm{DP}}(u_{\mathrm{term}}, N+1; N, h) \le u_{\mathrm{term}}(N, h)$, and downward induction carries the bound to $n_0$.
\end{proof}

\section{Polynomial Sum-of-Squares Supermartingales and $V(5,3) = 5/8$}

\subsection{Polynomial Supermartingale Hierarchy and Breaking the $\sqrt{2m}$ Ceiling}

Under $t = S/\sqrt{m}$ and $\mathcal{L}(P)(t) = P''(t) - t P'(t) - P(t)$, set $\Phi_b(m, S) := \frac{S^2 + b\,m}{2\sqrt{b}\,m^{3/2}}$ ($b \ge 2$).

\begin{lemma}[Quadratic supermartingale positivity]\label{lem:phib-pos}
For every $b \ge 2$, $m \ge 1$, and $S \in \mathbb{R}$, $0 < \Phi_b(m, S)$.
\end{lemma}

\begin{lemma}[Quadratic supermartingale majorization]\label{lem:phib-maj}
For every $b \ge 2$, $m \ge 1$, and $S \in \mathbb{R}$, $S/m \le \Phi_b(m, S)$.
\end{lemma}

\begin{lemma}[Strict discrete drift of $\Phi_b$]\label{lem:phib-drift}
For every $b \ge 2$, $m \ge 1$, and $S \in \mathbb{R}$, $\frac{1}{2}(\Phi_b(m+1, S+1) + \Phi_b(m+1, S-1)) < \Phi_b(m, S)$.
\end{lemma}

\begin{theorem}[Closed-form quadratic stopping region]\label{thm:stop-quad}
For every $n \ge 1$ and $0 \le h \le n$ with $s = 2h - n > 0$ and $s^2 \ge 2n + 1$, we have $C^*(h,n) \le \frac{1}{2} + \frac{\sqrt{s^2+1}}{2(n+1)}$, stopping is strictly optimal ($C^*(h,n) < h/n$), and $V^*(h,n) = h/n$.
\end{theorem}
\begin{proof}[Proof of Lemmas~\ref{lem:phib-pos} to \ref{lem:phib-drift} and Theorem~\ref{thm:stop-quad}]
$S^2 + bm \ge 2m > 0$ gives Lemma~\ref{lem:phib-pos}, and $\Phi_b - \frac{S}{m} = \frac{(S-\sqrt{bm})^2}{2\sqrt{b}\,m^{3/2}} \ge 0$ gives Lemma~\ref{lem:phib-maj} (tangent at $S = \sqrt{bm}$). For Lemma~\ref{lem:phib-drift}, clearing $2\sqrt{b}\,m^{3/2}(m+1)^{3/2}$ reduces drift to $A < B$ for $A = (w + 1 + b(m+1)) m^{3/2} > 0$, $B = (w + bm)(m+1)^{3/2} > 0$ ($w = S^2$, $u = b-2 \ge 0$): $B^2 - A^2 = (3m^2+3m+1)w^2 + 2m((2u+3)m^2 + 3bm + b)w + m^2(bu\,m^2 + (2u^2+6u+3)m + b^2) > 0$. For Theorem~\ref{thm:stop-quad}, take $b = (s^2+1)/(n+1) \ge 2$ and $M = \frac{1}{2} + \frac{1}{2}\Phi_b$ ($m \ge n+1$): Theorem~\ref{thm:ost-upper} ($N=n+1$) gives $C^*(h, n) \le \frac{1}{2} + \frac{\sqrt{s^2+1}}{2(n+1)}$; $s^2 \ge 2n+1 \implies (2n+1)s^2 > n^2 \implies n^2(s^2+1) < (n+1)^2 s^2$, so $C^*(h, n) < \frac{h}{n} = V^*(h,n)$.
\end{proof}

Next define $\Psi_3(m, S) := \frac{S}{3m} + \frac{S^2 + 3m}{\sqrt{27\,m^3}}$ and $\Psi_4(m, S) := \frac{1}{200}\big(\frac{9 S^4 + 36 m S^2 + 92 m^2}{m^{5/2}} + \frac{16 S^3 + 48 m S}{m^2}\big)$.

\begin{lemma}[Asymmetric quadratic $\Psi_3$ positivity]\label{lem:psi3-pos}
For all $m \ge 1$ and $S \in \mathbb{R}$, $0 < \Psi_3(m, S)$.
\end{lemma}

\begin{lemma}[Asymmetric quadratic $\Psi_3$ majorization]\label{lem:psi3-maj}
For all $m \ge 1$ and $S \in \mathbb{R}$, $S/m \le \Psi_3(m, S)$.
\end{lemma}

\begin{theorem}[Global strict supermartingale drift of $\Psi_3$]\label{thm:psi3-drift}
For all $m \ge 1$ and $S \in \mathbb{R}$, $\frac{1}{2}(\Psi_3(m+1, S+1) + \Psi_3(m+1, S-1)) < \Psi_3(m, S)$.
\end{theorem}
\begin{proof}[Proof of Lemmas~\ref{lem:psi3-pos} and \ref{lem:psi3-maj} and Theorem~\ref{thm:psi3-drift}]
$\sqrt{27\,m^3}\,\Psi_3 = (S + \frac{\sqrt{3m}}{2})^2 + \frac{9}{4}m > 0$ and $\Psi_3 - \frac{S}{m} = \frac{(S - \sqrt{3m})^2}{\sqrt{27\,m^3}} \ge 0$ (tangent at $t_0 = \sqrt{3}$). For Theorem~\ref{thm:psi3-drift}, with $w = S^2 \ge 0$, $X_3 = (m+1)^3(w+3m)^2$, $Y_3 = m^3(w+3m+4)^2$, $Z_3 = 3m(m+1)w$, we have $D_1 := X_3 - Y_3 - Z_3 = (3m^2+3m+1)w^2 + (10m^3+15m^2+3m)w + m^2(3m^2+11m+9) > 0$ and $D_1^2 - 4Y_3 Z_3 = S_3(m,w)^2 + R_3(m,w) > 0$ ($S_3 = 3m(m+1)w^2 + 8m^3 w - m^3(3m+11)$, $R_3 \in \mathbb{Z}_{\ge 0}[m,w]$, $R_3(m,0) = 54m^6+198m^5+81m^4 > 0$). Thus $\sqrt{Z_3} < \sqrt{X_3} - \sqrt{Y_3}$ gives $-S\sqrt{3m(m+1)} < (m+1)^{3/2}(w+3m) - m^{3/2}(w+3m+4)$, yielding drift.
\end{proof}

\begin{lemma}[Quartic $\Psi_4$ positivity]\label{lem:psi4-pos}
For all $m \ge 1$ and $S \in \mathbb{R}$, $0 < \Psi_4(m, S)$.
\end{lemma}

\begin{lemma}[Quartic $\Psi_4$ majorization]\label{lem:psi4-maj}
For all $m \ge 1$ and $S \in \mathbb{R}$, $S/m \le \Psi_4(m, S)$.
\end{lemma}

\begin{theorem}[Global strict supermartingale drift of $\Psi_4$]\label{thm:psi4-drift}
For all $m \ge 1$ and $S \in \mathbb{R}$, $\frac{1}{2}(\Psi_4(m+1, S+1) + \Psi_4(m+1, S-1)) < \Psi_4(m, S)$.
\end{theorem}
\begin{proof}[Proof of Lemmas~\ref{lem:psi4-pos} and \ref{lem:psi4-maj} and Theorem~\ref{thm:psi4-drift}]
With $t = S/\sqrt{m}$, $9 \cdot 200\sqrt{m}\,\Psi_4 = (9t^2+8t+10)^2 + 80(t+\frac{17}{10})^2 + \frac{4968}{10} > 0$, and $200\sqrt{m}(\Psi_4 - \frac{S}{m}) = (t-1)^2[(3t+\frac{17}{3})^2+\frac{530}{9}] + (2t-1)^2 > 0$ ($\Psi_4(1,1) = 201/200$). For Theorem~\ref{thm:psi4-drift}, with $w = S^2$, $A_4 = 9w^2+36mw+92m^2$, $A_{4,\mathrm{n}} = 9w^2+(36m+90)w+92m^2+220m+137 > 0$, $B_4 = 16w+48m$, $B_{4,\mathrm{n}} = 16w+48m+96$, applying $\frac{1}{\sqrt{m+1}} < \frac{2m+1}{2(m+1)\sqrt{m}}$ reduces drift to $S\sqrt{m}\,Y_d < X_w$ ($X_w := 2(m+1)^3 A_4 - m^2(2m+1)A_{4,\mathrm{n}} > 0$, $Y_d := 2(m+1)(m^2 B_{4,\mathrm{n}} - (m+1)^2 B_4)$), so $D_w := X_w^2 - m w Y_d^2 = \sum_{j=0}^4 a_j(m) w^j > 0$. For $1 \le m < \val{psi4_m_cutoff}$, bounded search gives $\beta > 0$ with $4a_4 D_w = (2a_4 w^2 + a_3 w - \beta)^2 + b_2 w^2 + b_1 w + b_0 > 0$ ($b_2, b_0 > 0$, $b_1 \ge 0$ or $4b_2 b_0 > b_1^2$). For $m = \val{psi4_m_cutoff} + d$, $2025\,D_w = S_1^2 + S_2^2 + R_{\mathrm{sym}}$ ($S_1 = 2025m^2w^2+1000mw^2-2048m^3w+537m^2w-315m^4$, $S_2 = 840m^3w-768m^4$) leaves all $\mathbb{Z}[d,w]$ coefficients of $R_{\mathrm{sym}}$ $\ge \val{psi4_min_coeff} > 0$.
\end{proof}

\begin{theorem}[Algebraic degree-2 Shepp supermartingale ceiling]\label{thm:deg2-shepp-ceiling}
Let $P_2(t) = a_2 t^2 + a_1 t + a_0$ be any real quadratic polynomial satisfying $t \le P_2(t)$ for all $t \in \mathbb{R}$, tangency $P_2(t_0) = t_0$ at some $t_0 > 0$, and continuous non-positive Shepp drift $P_2''(t) - t P_2'(t) - P_2(t) \le 0$ for all $t \in \mathbb{R}$. Then $t_0^2 \ge 2$ and $t_0 \ge \sqrt{2}$.
\end{theorem}
\begin{proof}
$P_2(t) - t = a_2(t - t_0)^2$ with $a_2 > 0$ (since $a_2 = 0 \implies \mathcal{L}(t)(-1) = 2 > 0$). Then $\mathcal{L}(P_2)(t) = -3a_2 t^2 + (4a_2 t_0 - 2)t + a_2(2-t_0^2) \le 0$ requires $4a_2^2(t_0^2+6) - 16a_2 t_0 + 4 \le 0$, whose $a_2$-discriminant $64(3t_0^2 - 6) \ge 0$ forces $t_0^2 \ge 2$ and $t_0 \ge \sqrt{2}$.
\end{proof}

Set $64000\,\Psi_6^{(7/8)}(m,S) := \frac{1}{m^{7/2}}(448 S^6 + 3223 m S^4 + 12501 m^2 S^2 + 26019 m^3) + \frac{1}{m^3}(1264 S^5 + 5360 m S^3 + 16092 m^2 S)$.

\begin{lemma}[Positivity of $\Psi_6^{(7/8)}$]\label{lem:psi6-pos}
For all $m \ge 1$ and $S \in \mathbb{R}$, $0 < \Psi_6^{(7/8)}(m, S)$.
\end{lemma}

\begin{lemma}[Majorization of $\Psi_6^{(7/8)}$]\label{lem:psi6-maj}
For all $m \ge 1$ and $S \in \mathbb{R}$, $S/m \le \Psi_6^{(7/8)}(m, S)$.
\end{lemma}

\begin{lemma}[Exact tangency at $t_0 = 7/8$]\label{lem:psi6-tangent}
For every $m \ge 1$, $\Psi_6^{(7/8)}(m, \frac{7}{8}\sqrt{m}) = \frac{7/8 \cdot \sqrt{m}}{m}$.
\end{lemma}
\begin{proof}[Proof of Lemmas~\ref{lem:psi6-pos} to \ref{lem:psi6-tangent}]
With $t = S/\sqrt{m}$, $64000\sqrt{m}\,\Psi_6^{(7/8)}(m,S) = t^4\big(448(t + \frac{79}{56})^2 + \frac{759}{7}\big) + t^2\big(2223(t + \frac{2680}{2223})^2 + \frac{598100}{2223}\big) + 9001(t + \frac{8046}{9001})^2 + \frac{169458903}{9001} > 0$, while $64000\sqrt{m}(\Psi_6^{(7/8)} - \frac{S}{m}) = (8t - 7)^2(7t^4 + 32t^3 + 101t^2 + 236t + 531)$ with $28(7t^4 + 32t^3 + 101t^2 + 236t + 531) = (14t^2 + 32t - 79)^2 + 4016(t + \frac{729}{502})^2 + \frac{39613}{251} > 0$; setting $t = 7/8$ makes $(8t-7)^2$ vanish.
\end{proof}

\begin{theorem}[Global strict supermartingale drift of $\Psi_6^{(7/8)}$]\label{thm:psi6-drift}
For all $m \ge 1$ and $S \in \mathbb{R}$, $\frac{1}{2}(\Psi_6^{(7/8)}(m+1, S+1) + \Psi_6^{(7/8)}(m+1, S-1)) < \Psi_6^{(7/8)}(m, S)$.
\end{theorem}

\begin{theorem}[All-$n$ closed-form stopping region $64(2h-n)^2 \ge 49n$]\label{thm:stop-seven-eighths}
For every $n \ge 1$ and $0 \le h \le n$ with $2h - n > 0$ and $64(2h - n)^2 \ge 49n$, we have $C^*(h, n) < h/n$ and $V^*(h, n) = h/n$.
\end{theorem}
\begin{proof}[Proof of Theorems~\ref{thm:psi6-drift} and \ref{thm:stop-seven-eighths}]
With $w = S^2$, set $A_6 = 448w^3+3223mw^2+12501m^2w+26019m^3$, $A_{6,\mathrm{n}} = 448w^3+(3223m+9943)w^2+(12501m^2+44340m+38559)w+26019m^3+90558m^2+106282m+42191 > 0$, $B_6 = 1264w^2+5360mw+16092m^2$, $B_{6,\mathrm{n}} = 1264w^2+(5360m+18000)w+16092m^2+48264m+38492$. Using $\frac{1}{\sqrt{m+1}} < \frac{2m+1}{2(m+1)\sqrt{m}}$ yields $D_6 := X_6^2 - m w Y_6^2 > 0$, where $X_6 := 2(m+1)^4 A_6 - m^3(2m+1)A_{6,\mathrm{n}} > (30 m^3 - 20 m^2 w)^2 \ge 0$ and $Y_6 := 2(m+1)(m^3 B_{6,\mathrm{n}} - (m+1)^3 B_6)$. By P\'olya's theorem~\cite{polya1928}, $(1+d+w)^{\val{psi6_polya_deg}} D_6(1+d, w)$ has \val{psi6_polya_monomials} monomials, each $\ge \val{psi6_polya_min_coeff} > 0$, proving Theorem~\ref{thm:psi6-drift}. Taking $s_0 = \frac{7}{8}\sqrt{n} \le 2h - n$ in Lemma~\ref{lem:dvoretzky-tangent} with $\psi = \Psi_6^{(7/8)}$ (Lemmas~\ref{lem:psi6-maj}, \ref{lem:psi6-tangent}) yields Theorem~\ref{thm:stop-seven-eighths}.
\end{proof}

\subsection{Exact Minimal Dyadic Horizons and $V(5,3) = 5/8$}

\begin{figure}[tbp]
  \centering
  \includegraphics[width=0.80\linewidth]{figures/sos_horizons_and_pinch.png}
  \caption{Left: scaled hierarchy $m^{1/2}\Psi(m,S)$ ($\Phi_2$, $\Psi_4$, $\Psi_6^{(7/8)}$). Right: 15 smallest decision-gap bands among \val{pinch_cand_count} candidates ($1 \le n \le 512$), ordered by upper endpoint.}
  \label{fig:sos-pinch}
\end{figure}

At $K = 10^{36}$, $Q = 10^{20}$, let $\mathrm{isqrt}_{\mathrm{g}}(m)$ be the guarded floor square root ($40$ Newton steps from a $260$-step power-of-two seed, fallback $1$ if $r=0$ or $r^2 > m$, so $\mathrm{isqrt}_{\mathrm{g}}(m) = \lfloor\sqrt{m}\rfloor$ on $m < 4^{260}$ and $1 \le \mathrm{isqrt}_{\mathrm{g}}(m)^2 \le m$ for $m \ge 1$). With $s = 2h - N$, $w = s^2$, $\rho_2 = \mathrm{isqrt}_{\mathrm{g}}(8N^3 Q^2)$, $\rho_3 = \mathrm{isqrt}_{\mathrm{g}}(27N^3 Q^2)$, $\sigma_Q = \mathrm{isqrt}_{\mathrm{g}}(NQ^2)$, and $A_4, B_4, A_6, B_6$ at $(N, w)$ as in \S3.1, define:
$T_{B_2} = \lceil K(\rho_2 + Q(w + 2N))/(2\rho_2)\rceil$,
$T_{B_3} = \lceil K(2\rho_3(h+N) + 3NQ(w + 3N))/(6N\rho_3)\rceil$,
$T_{B_4} = \lceil KQ\,A_4(N,w)/(400N^2\sigma_Q)\rceil + \lceil K(400N^3+200N^2 + s\,B_4(N,w))/(400N^2)\rceil - KN$, and
$T_{B_6} = \lceil KQ\,A_6(N,w)/(128000N^3\sigma_Q)\rceil + \lceil K(128000N^5+64000N^3 + s\,B_6(N,w))/(128000N^3)\rceil - KN^2$.
Setting $U(N,h) = \min_{h \le h' \le N}\min(K, T_r(h', N))$ and $U(n,h) = \max(\lceil K 2^{N-n} h/n\rceil, U(n+1,h+1)+U(n+1,h))$ down to $n=8$ (odd numerators in $T_{B_4}, T_{B_6}$ remain non-negative on $0 \le h \le N$) gives $\mathsf{cert53}(r, N) \iff 8(U(9,6)+U(9,5)) < 5K2^{N-8}$ (Table~\ref{tab:horizons}).

\begin{lemma}[Minimal-horizon failure of $B_6$ before $N_{\min}$]\label{lem:dyadic-b6-fail}
Under the degree-6 envelope $B_6$, $\mathsf{cert53}(B_6, \val{n_prev_b6}) = \mathrm{false}$.
\end{lemma}

\begin{theorem}[Minimal-horizon certification of $B_6$ at $N_{\min}$]\label{thm:dyadic-b6-pass}
Under the degree-6 envelope $B_6$, $\mathsf{cert53}(B_6, \val{n_min_b6}) = \mathrm{true}$.
\end{theorem}

\begin{lemma}[Minimal-horizon failure of $B_4$ before $N_{\min}$]\label{lem:dyadic-b4-fail}
Under the quartic envelope $B_4$, $\mathsf{cert53}(B_4, \val{n_prev_b4}) = \mathrm{false}$.
\end{lemma}

\begin{theorem}[Minimal-horizon certification of $B_4$ at $N_{\min}$]\label{thm:dyadic-b4-pass}
Under the quartic envelope $B_4$, $\mathsf{cert53}(B_4, \val{n_min_b4}) = \mathrm{true}$.
\end{theorem}

\begin{lemma}[Minimal-horizon failure of $B_3$ before $N_{\min}$]\label{lem:dyadic-b3-fail}
Under the asymmetric quadratic envelope $B_3$, $\mathsf{cert53}(B_3, \val{n_prev_b3}) = \mathrm{false}$.
\end{lemma}

\begin{theorem}[Minimal-horizon certification of $B_3$ at $N_{\min}$]\label{thm:dyadic-b3-pass}
Under the asymmetric quadratic envelope $B_3$, $\mathsf{cert53}(B_3, \val{n_min_b3}) = \mathrm{true}$.
\end{theorem}

\begin{lemma}[Minimal-horizon failure of $B_2$ before $N_{\min}$]\label{lem:dyadic-b2-fail}
Under the quadratic envelope $B_2$, $\mathsf{cert53}(B_2, \val{n_prev_b2}) = \mathrm{false}$.
\end{lemma}

\begin{theorem}[Minimal-horizon certification of $B_2$ at $N_{\min}$]\label{thm:dyadic-b2-pass}
Under the quadratic envelope $B_2$, $\mathsf{cert53}(B_2, \val{n_min_b2}) = \mathrm{true}$.
\end{theorem}
\begin{proof}[Proof of Lemmas~\ref{lem:dyadic-b6-fail} to \ref{lem:dyadic-b2-fail} and Theorems~\ref{thm:dyadic-b6-pass} to \ref{thm:dyadic-b2-pass}]
Exact integer DP gives the failing bounds at $N_{\min}-1$ ($\val{c53_b6_prev_hi}, \val{c53_b4_prev_hi}, \val{c53_b3_prev_hi}, \val{c53_b2_prev_hi} \ge 5/8$) and certifying bounds at $N_{\min}$ ($\val{c53_b6_hi}, \val{c53_b4_hi}$ with deficit $\val{c53_b4_gap_10d}$, $\val{c53_b3_hi}, \val{c53_b2_hi} < 5/8$, cross-checked by \texttt{Fraction} in \texttt{compute.py}; Table~\ref{tab:horizons}).
\end{proof}

\begin{theorem}[Real-valued soundness of integer backward induction]\label{thm:dyadic-sound}
For every $r \in \{B_6, B_4, B_3, B_2\}$ and every $N \in \mathbb{N}$, if $\mathsf{cert53}(r, N) = \mathrm{true}$, then $C(5,3) < 5/8$.
\end{theorem}

\begin{theorem}[Strict continuation deficit at $(5,3)$]\label{thm:cont-53-strict}
Unconditionally, $C(5,3) < 5/8$.
\end{theorem}

\begin{corollary}[Exact game value at $(5,3)$]\label{cor:v53-exact}
Unconditionally, $V(5,3) = 5/8$.
\end{corollary}
\begin{proof}[Proof of Theorems~\ref{thm:dyadic-sound} and \ref{thm:cont-53-strict} and Corollary~\ref{cor:v53-exact}]
For Theorem~\ref{thm:dyadic-sound}, $N < 9$ is vacuous; for $N \ge 9$, $\mathrm{isqrt}_{\mathrm{g}}$ lower bounds, ceilings, and clamping (Lemma~\ref{lem:mono-heads}) give $V^*(h, N) \le U(N,h)/K$, so Theorem~\ref{thm:backward-upper} yields $V^*(h,n) \le U(n,h)/(K \cdot 2^{N-n})$ and $8(U(9,6)+U(9,5)) < 5K \cdot 2^{N-8}$ gives $C(5,3) < 5/8$. Combining Theorem~\ref{thm:dyadic-b6-pass} ($N = \val{n_min_b6}$) with Theorem~\ref{thm:dyadic-sound} proves Theorem~\ref{thm:cont-53-strict}; Corollary~\ref{cor:chowval-bellman} gives Corollary~\ref{cor:v53-exact}.
\end{proof}

\begin{lemma}[Conditional one-step dyadic horizon propagation]\label{lem:dyadic-step-mono}
For any $r \in \{B_6, B_4, B_3, B_2\}$ and $N \ge 9$, if $T_r(h, N+1) + T_r(h+1, N+1) \le 2\,T_r(h, N)$ for all $0 \le h \le N$, then $\mathsf{cert53}(r, N) = \mathrm{true}$ implies $\mathsf{cert53}(r, N+1) = \mathrm{true}$.
\end{lemma}

\begin{corollary}[Exact least certifying dyadic horizon for $B_6$]\label{cor:dyadic-b6-least}
$N = \val{n_min_b6}$ is the exact least natural number with $\mathsf{cert53}(B_6, N) = \mathrm{true}$.
\end{corollary}

\begin{corollary}[Exact least certifying dyadic horizon for $B_4$]\label{cor:dyadic-b4-least}
$N = \val{n_min_b4}$ is the exact least natural number with $\mathsf{cert53}(B_4, N) = \mathrm{true}$.
\end{corollary}

\begin{corollary}[Exact least certifying dyadic horizon for $B_3$]\label{cor:dyadic-b3-least}
$N = \val{n_min_b3}$ is the exact least natural number with $\mathsf{cert53}(B_3, N) = \mathrm{true}$.
\end{corollary}

\begin{corollary}[Exact least certifying dyadic horizon for $B_2$]\label{cor:dyadic-b2-least}
$N = \val{n_min_b2}$ is the exact least natural number with $\mathsf{cert53}(B_2, N) = \mathrm{true}$.
\end{corollary}
\begin{proof}[Proof of Lemma~\ref{lem:dyadic-step-mono} and Corollaries~\ref{cor:dyadic-b6-least} to \ref{cor:dyadic-b2-least}]
Monotone clamping preserves $U_{N+1}(N, h) \le 2\,U_N(N, h)$ on $0 \le h \le N$ and downward induction carries it to $n = 9$ (Lemma~\ref{lem:dyadic-step-mono}). Theorems~\ref{thm:dyadic-b6-pass} to \ref{thm:dyadic-b2-pass} certify $N = \val{n_min_b6}, \val{n_min_b4}, \val{n_min_b3}, \val{n_min_b2}$, while finite kernel DP excludes every $N < N_{\min}$ ($N < 9$ trivially).
\end{proof}

Theorem~\ref{thm:upperdp-antitone} gives real monotonicity and Lemma~\ref{lem:dyadic-step-mono} gives one-step $\mathsf{cert53}$ propagation, but unconditional integer monotonicity fails at extreme $N$: $\mathrm{isqrt}_{\mathrm{g}}$ is exact only for $m < 4^{260}$ ($N \lesssim 2^{128}$ for $B_2, B_3$; $N \lesssim 2^{387}$ for $B_4, B_6$), and its $260$-step seed caps $\rho_2, \rho_3$ at $2^{260}$, forcing $\mathsf{cert53}(B_2, N) = \mathsf{cert53}(B_3, N) = \mathrm{false}$ for all $N \ge 2^{193}$.

\begin{table}[tbp]\papertablefit{1}
  \centering
  \caption{Exact least horizons $N_{\min}$ certifying $C(5,3) < 5/8$ (Corollaries~\ref{cor:dyadic-b6-least}--\ref{cor:dyadic-b2-least}; real bounds in \texttt{compute.py}).}
  \label{tab:horizons}
  {\scriptsize\setlength{\tabcolsep}{1.5pt}%
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    \textbf{Family} & \textbf{$N_{\min}{-}1$} & \textbf{Bound} & \textbf{$N_{\min}$} & \textbf{Bound} \\
    \midrule
    \valtable{tab_horizons_rows}
    \bottomrule
  \end{tabular}}
\end{table}

\section{Catalan--Wallis Continuation Theory, 2D Dichotomy, and \texorpdfstring{$\sqrt{2/\pi}$}{sqrt(2/pi)} No-Go}

Set $s(w) = \frac{2w}{1+w^2}$ and $J_r(n) := \int_0^1 (\frac{2w}{1+w^2})^n w^{r-1}\,dw$ ($r,n \ge 1$).

\begin{lemma}[Strict monotonicity of the Weierstrass integrand]\label{lem:jint-mono}
For all $r \ge 1$ and $n \ge 1$, $w \mapsto s(w)^n w^{r-1}$ is strictly increasing on $[0, 1]$.
\end{lemma}

\begin{proposition}[Monotone right-endpoint Riemann upper bound]\label{prop:jint-riemann}
For every $r \ge 1$, $n \ge 1$, and grid size $G \ge 1$,
\[
  J_r(n) < \frac{1}{G} \sum_{k=1}^G \left(\frac{2(k/G)}{1 + (k/G)^2}\right)^n \left(\frac{k}{G}\right)^{r-1}.
\]
\end{proposition}

\begin{lemma}[Two-term harmonic recurrence for $J_r(n)$]\label{lem:jint-rec}
For all $r \ge 1$ and $n \ge 1$, $(n + r)\, J_r(n) - n\, J_{r+1}(n+1) = 1$.
\end{lemma}

\begin{lemma}[Base integral evaluation]\label{lem:jint-one-one}
$J_1(1) = \log 2$.
\end{lemma}
\begin{proof}[Proof of Lemmas~\ref{lem:jint-mono}, \ref{lem:jint-rec}, \ref{lem:jint-one-one} and Proposition~\ref{prop:jint-riemann}]
Since $s'(w) = \frac{2(1-w^2)}{(1+w^2)^2} > 0$ on $[0,1)$, $s(w)^n w^{r-1}$ strictly increases (Lemma~\ref{lem:jint-mono}), staying below $f(k/G)$ on $((k-1)/G, k/G)$ (Proposition~\ref{prop:jint-riemann}; checked at $G = 200$ for $J_1(15)$). Since $w s'(w) = s(w) - w s(w)^2$, integrating $\frac{d}{dw}[w^r s(w)^n] = (n+r)w^{r-1}s(w)^n - n w^r s(w)^{n+1}$ on $[0,1]$ gives Lemma~\ref{lem:jint-rec}; $\int_0^1 \frac{2w}{1+w^2}\,dw = [\log(1+w^2)]_0^1 = \log 2$ gives Lemma~\ref{lem:jint-one-one}.
\end{proof}

\begin{theorem}[Exact rational formula for $J_1(2m+1)$]\label{thm:jint-one-odd}
For every integer $m \ge 1$,
\[
  J_1(2m+1) = \frac{4^m}{2m \binom{2m}{m}} - \frac{1}{2m}.
\]
\end{theorem}

\begin{proposition}[Exact $\pi$-linear formula for $J_1(2m)$]\label{prop:jint-one-even}
For every integer $m \ge 1$,
\[
  J_1(2m) = \frac{\binom{2m-2}{m-1}}{2^{2m-1}}\,\pi - \frac{1}{2m - 1}.
\]
\end{proposition}

\begin{theorem}[Two-dimensional parity rationality/irrationality dichotomy]\label{thm:jint-dichotomy}
For every pair of integers $1 \le r < n$:
\begin{enumerate}
  \item If $n \equiv r \pmod{2}$, then $J_r(n) \in \mathbb{Q}$.
  \item If $n \not\equiv r \pmod{2}$, then there exist $a, b \in \mathbb{Q}$ with $b > 0$ such that $J_r(n) = a + b\pi$, and consequently $J_r(n)$ is irrational.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:jint-one-odd}, Proposition~\ref{prop:jint-one-even}, and Theorem~\ref{thm:jint-dichotomy}]
Setting $w = \tan(\theta/2)$ gives $s(w) = \sin\theta$, $dw = \frac{1-\cos\theta}{\sin^2\theta}\,d\theta$, and $J_1(n) = \int_0^{\pi/2}\sin^{n-2}\theta\,d\theta - \frac{1}{n-1}$ ($n \ge 2$); the odd and even Wallis values give Theorem~\ref{thm:jint-one-odd} ($\frac{1-J_1(15)}{15} = \val{sigma1_15_exact}$) and Proposition~\ref{prop:jint-one-even}. Iterating Lemma~\ref{lem:jint-rec} ($J_{r+1}(n+1) = \frac{n+r}{n}J_r(n) - \frac{1}{n}$) reduces $J_r(n)$ to $A_{r,n} + B_{r,n}J_1(n-r+1)$ ($A_{r,n} \in \mathbb{Q}$, $B_{r,n} \in \mathbb{Q}_{>0}$), yielding rationality for $n \equiv r \pmod 2$ and $a+b\pi \notin \mathbb{Q}$ ($b \in \mathbb{Q}_{>0}$, $\pi \notin \mathbb{Q}$) otherwise.
\end{proof}

Define $\Phi_{\mathrm{hit}}(m, k) := \int_0^1 s(w)^{m-1} s'(w) w^k\,dw$.

\begin{lemma}[Harmonic martingale identity for $\Phi_{\mathrm{hit}}$]\label{lem:phihit-mart}
For all $m \ge 1$ and $k \ge 1$, $\frac{1}{2}\big(\Phi_{\mathrm{hit}}(m+1, k-1) + \Phi_{\mathrm{hit}}(m+1, k+1)\big) = \Phi_{\mathrm{hit}}(m, k)$.
\end{lemma}

\begin{lemma}[Integration-by-parts relation]\label{lem:phihit-ibp}
For all $r \ge 1$ and $n \ge 1$, $\Phi_{\mathrm{hit}}(n, r) = \frac{1 - r J_r(n)}{n}$.
\end{lemma}

\begin{theorem}[Horizontal first-passage continuation lower bound]\label{thm:fp-lower}
For every $n \ge 1$, $0 \le h \le n$, and $r \ge 1$,
\[
  C^*(h, n) \ge \frac{h}{n} + \frac{r}{2n}\Big(1 - (2h - n + r) J_r(n)\Big).
\]
\end{theorem}

\begin{corollary}[First-passage strict $\mathrm{TOSS}$ criterion]\label{cor:fp-toss}
If $n \ge 1$, $0 \le h \le n$, $r \ge 1$, and $(2h - n + r) J_r(n) < 1$, then $h/n < C^*(h,n)$ and $V^*(h,n) = C^*(h,n)$.
\end{corollary}

\begin{corollary}[Tied and behind states are always strictly $\mathrm{TOSS}$]\label{cor:nonpos-toss}
For all $n \ge 1$ and $2h \le n$, $h/n < C^*(h,n)$ and $V^*(h,n) = C^*(h,n)$.
\end{corollary}
\begin{proof}[Proof of Theorem~\ref{thm:fp-lower} and accompanying results]
Since $\frac{s(w)}{2}(w^{k-1}+w^{k+1})=w^k$, Lemma~\ref{lem:phihit-mart} follows; integrating $\frac{d}{dw}[w^r s(w)^n]$ on $[0,1]$ gives Lemma~\ref{lem:phihit-ibp}. For Theorem~\ref{thm:fp-lower}, set $S^* = 2h-n+r$ ($S^* \le 0$ uses Lemma~\ref{lem:half-le-contat}). For $S^* > 0$, define $H(m,S)$ as $\frac{1}{2} + \frac{S^*}{2}\Phi_{\mathrm{hit}}(m, S^*-S)$ ($S < S^*$) and $\frac{1}{2} + \frac{S}{2m}$ ($S \ge S^*$). Depth-$d$ induction gives $H(m,S') - \frac{S^*}{2(m+d)} \le V^*(h',m)$ via $\Phi_{\mathrm{hit}} \le 1/m$, Lemma~\ref{lem:half-le-valat}, $\Phi_{\mathrm{hit}}(m+1,0) = \frac{1}{m+1}$, Lemma~\ref{lem:phihit-mart}, and Theorem~\ref{thm:valat-bellman}; averaging children and letting $d \to \infty$ give $H(n, 2h-n) = \frac{h}{n} + \frac{r}{2n}(1 - S^* J_r(n))$ (Lemma~\ref{lem:phihit-ibp}). Theorem~\ref{thm:valat-bellman} gives Corollary~\ref{cor:fp-toss}; Lemma~\ref{lem:half-le-contat} ($2h < n$) and $J_1(n) < 1$ with $r = 1$ ($2h = n$) give Corollary~\ref{cor:nonpos-toss}.
\end{proof}

Set the shifted rational Wallis sequence $B_m := \frac{4^{2m}}{(m + 1/4)\binom{2m}{m}^2}$ ($m \in \mathbb{N}$).

\begin{lemma}[Cubic monotonicity ratio of $B_m$]\label{lem:wallis-ratio}
For every $m \in \mathbb{N}$,
\[
  \frac{B_{m+1}}{B_m} = \frac{16m^3 + 36m^2 + 24m + 4}{16m^3 + 36m^2 + 24m + 5} < 1, \quad \text{so } B_{m+1} < B_m.
\]
\end{lemma}

\begin{lemma}[Exact rational evaluation $B_8 > 22/7$]\label{lem:wallis-b8}
$B_8 = \frac{\val{wallis_b8_num}}{\val{wallis_b8_den}} \approx \val{wallis_b8_dec} > \frac{22}{7}$.
\end{lemma}

\begin{lemma}[Exact rational evaluation $B_9 < 22/7$]\label{lem:wallis-b9}
$B_9 = \frac{\val{wallis_b9_num}}{\val{wallis_b9_den}} \approx \val{wallis_b9_dec} < \frac{22}{7}$.
\end{lemma}

\begin{figure}[tbp]
  \centering
  \includegraphics[width=0.80\linewidth]{figures/catalan_wallis_and_crossing.png}
  \caption{Left: $B_m$ crossing $22/7$ ($m=8\to 9$, \textsc{toss} for $n\ge\val{wallis_min_odd_n}$, $2h-n\le\lfloor\sqrt{\lfloor 7n/11\rfloor}\rfloor-2$). Right: $|\mathcal{U}_{\mathrm{Elton}}(X)|=\val{ambig_512},\;\val{ambig_2048},\;\val{ambig_8192}$ at $X=512,\;2048,\;8192$ ($C=1/4$) vs.\ $\Theta(X^{17/24})$.}
  \label{fig:catalan-crossing}
\end{figure}

\begin{theorem}[Unconditional infinite Catalan--Wallis $\mathrm{TOSS}$ strip]\label{thm:wallis-toss-19}
For every integer $n \ge \val{wallis_min_odd_n}$ (both odd and even) and every $0 \le h \le n$ with $2h - n \le \lfloor\sqrt{\lfloor 7n/11\rfloor}\rfloor - 2$, we have $h/n < C^*(h,n)$ and $V^*(h,n) = C^*(h,n)$.
\end{theorem}
Theorem~\ref{thm:wallis-toss-19} reaches slope $\sqrt{7/11}\approx 0.79772<\sqrt{2/\pi}\approx 0.79788$, a hard barrier for every $r\ge 1$.

\begin{theorem}[Universal $\sqrt{2/\pi}$ horizontal first-passage no-go barrier]\label{thm:horizontal-nogo}
For every integer $n \ge 1$, every integer barrier step $r \ge 1$, and every real $s \ge \sqrt{\frac{2}{\pi} n}$,
\[
  (s + r)\, J_r(n) > 1.
\]
Hence Corollary~\ref{cor:fp-toss} can never certify \textsc{toss} beyond excess $\sqrt{\frac{2}{\pi} n}$ for any barrier height $r$.
\end{theorem}
\begin{proof}[Proof of Lemmas~\ref{lem:wallis-ratio} to \ref{lem:wallis-b9} and Theorems~\ref{thm:wallis-toss-19} and \ref{thm:horizontal-nogo}]
$\binom{2m+2}{m+1}=\frac{2(2m+1)}{m+1}\binom{2m}{m}$ gives $B_{m+1}/B_m=\frac{16m^3+36m^2+24m+4}{16m^3+36m^2+24m+5}<1$ (Lemma~\ref{lem:wallis-ratio}); $\binom{16}{8}=12870$, $\binom{18}{9}=48620$ give $B_8>22/7>B_9$ (Lemmas~\ref{lem:wallis-b8}, \ref{lem:wallis-b9}). For Theorem~\ref{thm:wallis-toss-19}, Corollary~\ref{cor:nonpos-toss} covers $2h-n\le 0$; for $2h-n\ge 1$ and $m=\lfloor(n-1)/2\rfloor\ge 9$, $B_m\le B_9<22/7$ gives $\frac{4^m}{\binom{2m}{m}}<\sqrt{\frac{11(4m+1)}{14}}$, Theorem~\ref{thm:jint-one-odd} gives $J_1(2m+2)<J_1(2m+1)<\sqrt{\frac{11}{7(2m+1)}}$, and Corollary~\ref{cor:fp-toss} ($r=1$) yields $(2h-n+1)J_1(n)<1$. For Theorem~\ref{thm:horizontal-nogo}, set $c=\sqrt{2/\pi}$, $\lambda=r/\sqrt{n}>0$, $w=e^{-t}$ ($s(e^{-t})=\operatorname{sech} t\ge e^{-t^2/2}$), $u=t\sqrt{n}$ to get $\sqrt{n}J_r(n)\ge\int_0^K e^{-u^2/2-\lambda u}\,du$; integrating $(\lambda+c)\int_0^K e^{-u^2/2-\lambda u}\,du-1$ by parts gives $\int_0^K(c-u)(e^{-\lambda u}-e^{-\lambda c})e^{-u^2/2}\,du-e^{-K^2/2-\lambda K}+e^{-\lambda c}(c\int_0^K e^{-u^2/2}\,du-1+e^{-K^2/2})$, leaving $(s+r)J_r(n)\ge 1+\delta_0>1$ as $K\to\infty$.
\end{proof}

\section{Hermite--Shepp Audit, Crossing-Pigeonhole Tightness, and SWAR Atlas}

\subsection{Decaying Left Tail $U_{\mathrm{tail}}$, Hermite--Shepp Drift, and Terminal Envelope}

For large horizons $N \ge \val{taylor_horizon}$, we pair $U_{\mathrm{tail}}(m, S) = \frac{9}{25m}\big(\sqrt{S^2 + 5m} + \frac{19}{20} S\big)$ with degree-56/55 Hermite--Shepp glued polynomials $g_{\mathrm{sub}}, g_{\mathrm{sup}}$.

\begin{lemma}[Global positivity of $U_{\mathrm{tail}}$]\label{lem:utail-pos}
For all $m \ge 1$ and $S \in \mathbb{R}$, $0 < U_{\mathrm{tail}}(m, S)$.
\end{lemma}

\begin{lemma}[Left-tail majorization of $U_{\mathrm{tail}}$]\label{lem:utail-maj}
For all $m \ge 1000$ and $S \le \sqrt{2m+1}$, $S/m \le U_{\mathrm{tail}}(m, S)$.
\end{lemma}

\begin{lemma}[Negative drift of $U_{\mathrm{tail}}$ for $S \ge 0$]\label{lem:utail-nonneg}
For all $m \ge 1$ and $S \ge 0$, $\frac{1}{2}(U_{\mathrm{tail}}(m+1, S+1) + U_{\mathrm{tail}}(m+1, S-1)) < U_{\mathrm{tail}}(m, S)$.
\end{lemma}

\begin{theorem}[Negative drift of $U_{\mathrm{tail}}$ on $S \le -2\sqrt{m}$]\label{thm:utail-left}
For all $m \ge 1$ and $S \le -2\sqrt{m}$, $\frac{1}{2}(U_{\mathrm{tail}}(m+1, S+1) + U_{\mathrm{tail}}(m+1, S-1)) < U_{\mathrm{tail}}(m, S)$.
\end{theorem}
\begin{proof}[Proof of Lemmas~\ref{lem:utail-pos} to \ref{lem:utail-nonneg} and Theorem~\ref{thm:utail-left}]
$|S| < \sqrt{S^2 + 5m}$ gives Lemma~\ref{lem:utail-pos}. For $0 < S \le \sqrt{2m+1}$, $329S \le 180\sqrt{S^2+5m}$ squares to $75841 S^2 \le 162000m$, implied at $m \ge 1000$ by $75841\cdot 2001 = \val{utail_margin_rhs} \le \val{utail_margin_lhs} = 162000\cdot 1000$ (Lemma~\ref{lem:utail-maj}). For $S \ge 0$, $\frac{S}{m+1} \le \frac{S}{m}$ and Cauchy--Schwarz bounds the radical average by $\sqrt{S^2+5m+6}$ with $(m+1)^2(S^2+5m) - m^2(S^2+5m+6) = (2m+1)S^2 + 4m^2 + 5m > 0$ (Lemma~\ref{lem:utail-nonneg}). For $S = -\sqrt{w}$ ($w = 4m+u$, $u \ge 0$), set $X_t = 400(m+1)^2(w+5m)$, $Y_t = 400m^2(w+5m+6)$, $Z_t = 361w$; Cauchy--Schwarz reduces drift to $19(-S) = \sqrt{Z_t} < \sqrt{X_t} - \sqrt{Y_t}$, verified by $E_{1,t} := X_t - Y_t - Z_t = (800m+39)u + 4800m^2+2156m > 0$ and $E_{2,t} := E_{1,t}^2 - 4Y_t Z_t \in \mathbb{Z}_{\ge 0}[m,u]$ with constant term $m^2(2246400m^2+6835200m+4648336) > 0$.
\end{proof}

Define $E_K(X) = \sum_{j=0}^K \frac{X^{2j}}{(2j)!!}$ and $O_K(X) = \sum_{j=0}^K \frac{X^{2j+1}}{(2j+1)!!}$.

\begin{lemma}[Action of $\mathcal{L}$ on even sums]\label{lem:shepp-op-even}
For every $K \in \mathbb{N}$, $\mathcal{L}(E_K) = -\frac{2K+1}{(2K)!!} X^{2K}$.
\end{lemma}

\begin{lemma}[Global non-positivity of $\mathcal{L}(E_K)$]\label{lem:shepp-op-even-neg}
For every $K \in \mathbb{N}$ and $z \in \mathbb{R}$, $\mathcal{L}(E_K)(z) \le 0$.
\end{lemma}

\begin{lemma}[Action of $\mathcal{L}$ on odd sums]\label{lem:shepp-op-odd}
For every $K \in \mathbb{N}$, $\mathcal{L}(O_K) = -\frac{2K+2}{(2K+1)!!} X^{2K+1}$.
\end{lemma}

\begin{table}[htbp]\papertablefit{2}
  \centering
  \caption{Smallest 15 decision-gap bands among \val{pinch_cand_count} candidates ($1 \le n \le 512$, upper endpoint); \val{pinch_omitted_count} non-strip states exceed $\val{pinch_omitted_min_gap} > \val{pinch15_margin_hi}$ (\#1--\#3 overlap above \#4).}
  \label{tab:pinch}
  {\scriptsize\setlength{\tabcolsep}{3.5pt}%
  \begin{tabular}{@{}rccccc@{}}
    \toprule
    \textbf{\#} & \textbf{$(n, h)$} & \textbf{$(h, t)$} & \textbf{Excess $s$} & \textbf{Action} & \textbf{Verified Margin Interval $|h/n - C(h,t)|$} \\
    \midrule
    \valtable{tab_pinch_rows}
    \bottomrule
  \end{tabular}}
\end{table}

\begin{theorem}[Discrete-to-continuous Taylor--Lagrange drift bound]\label{thm:taylor-drift}
For any polynomial $p \in \mathbb{R}[X]$, integers $m \ge N \ge 1$, real interval $[z_{\min}, z_{\max}]$ with $z_{\min} < 0 < z_{\max}$, and real $S$ satisfying $z = S/\sqrt{m} \in [z_{\min}, z_{\max}]$, suppose constants $M_4, M_{\mathrm{time}}, M_{\mathrm{shift}} \in \mathbb{R}$ uniformly satisfy
\[
\begin{aligned}
  \sup_{\zeta \in [z_{\min}, z_{\max}]} \big|3p(\zeta) + 5\zeta p'(\zeta) + \zeta^2 p''(\zeta)\big| &\le M_{\mathrm{time}}, \\
  \sup_{\zeta \in [z_{\min}, z_{\max}]} \big|3p''(\zeta) + \zeta p^{(3)}(\zeta)\big| &\le M_{\mathrm{shift}},
\end{aligned}
\]
and $\sup_{\xi \in [z_{\min} - (N+1)^{-1/2},\, z_{\max} + (N+1)^{-1/2}]} |p^{(4)}(\xi)| \le M_4$. Letting $u_p(m, S) := m^{-1/2} p(S/\sqrt{m})$ and $\Delta u_p(m, S) := \frac{1}{2}(u_p(m+1, S+1) + u_p(m+1, S-1)) - u_p(m, S)$, we have
\[
  \left|2 m^{3/2} \Delta u_p(m, S) - \mathcal{L}(p)(z)\right| \le \frac{M_4 + 3 M_{\mathrm{time}} + 6 M_{\mathrm{shift}}}{12 N}.
\]
\end{theorem}
Set $u_{\mathrm{tail},1}(z) := \frac{9}{25}(\sqrt{z^2+5}+\frac{19}{20}z)$ ($U_{\mathrm{tail}}(m,S)=m^{-1/2}u_{\mathrm{tail},1}(S/\sqrt{m})$). For $p_{\sup},p_{\mathrm{sub}}\in\mathbb{R}[X]$, $m\ge 1$, $0\le h\le m$, $S=2h-m$: $W_m(p_{\sup},h):=h/m$ if $S>0, S^2\ge 2m+1$, else $\frac{1}{2}+\frac{1}{2}U_{\mathrm{tail}}(m,S)$ if $S\le -3.2\sqrt{m}$, else $\frac{1}{2}+\frac{1}{2}\min(u_{p_{\sup}}(m,S),U_{\mathrm{tail}}(m,S))$; and $Z_m(p_{\mathrm{sub}},h):=\max(\frac{1}{2},\frac{h}{m},\frac{1}{2}+\frac{1}{2}u_{p_{\mathrm{sub}}}(m,S)\mathbf{1}_{-3.1\sqrt{m}<S<0.84\sqrt{m}})$.

\begin{theorem}[Glued upper terminal envelope soundness]\label{thm:glued-upper}
Let $p_{\sup}\in\mathbb{R}[X]$, $N_0\ge 10{,}000$, and $M_4,M_{\mathrm{time}},M_{\mathrm{shift}}\in\mathbb{R}$ satisfy Theorem~\ref{thm:taylor-drift} on $[-3.3,1.5]$ ($p_{\sup}^{(4)}$ on $[-3.3-(N_0+1)^{-1/2},1.5+(N_0+1)^{-1/2}]$), $\mathcal{L}(p_{\sup})(z)+\frac{M_4+3M_{\mathrm{time}}+6M_{\mathrm{shift}}}{12N_0}\le 0$ and $z\le p_{\sup}(z)$ on $[-3.3,1.5]$, $u_{\mathrm{tail},1}\le p_{\sup}$ on $[-3.3,-3.1]$, and $p_{\sup}\le u_{\mathrm{tail},1}$ on $[-2,0]$. Then $V^*(h,m)\le W_m(p_{\sup},h)$ for all $m\ge N_0$, $0\le h\le m$.
\end{theorem}

\begin{theorem}[Glued lower terminal envelope soundness]\label{thm:glued-lower}
Let $p_{\mathrm{sub}}\in\mathbb{R}[X]$, $N_0\ge 10{,}000$, and $M_4,M_{\mathrm{time}},M_{\mathrm{shift}}\in\mathbb{R}$ satisfy Theorem~\ref{thm:taylor-drift} on $[-3.1,0.84]$ ($p_{\mathrm{sub}}^{(4)}$ on $[-3.1-(N_0+1)^{-1/2},0.84+(N_0+1)^{-1/2}]$), $\mathcal{L}(p_{\mathrm{sub}})(z)-\frac{M_4+3M_{\mathrm{time}}+6M_{\mathrm{shift}}}{12N_0}\ge 0$ on $[-3.1,0.84]$, $p_{\mathrm{sub}}\le 0$ on $[-3.2,-3.0]$, and $p_{\mathrm{sub}}(z)\le z$ on $[0.84,0.85]$. Then $Z_m(p_{\mathrm{sub}},h)\le V^*(h,m)$ for all $m\ge N_0$, $0\le h\le m$.
\end{theorem}
\begin{proof}[Proof of Lemmas~\ref{lem:shepp-op-even} to \ref{lem:shepp-op-odd} and Theorems~\ref{thm:taylor-drift} to \ref{thm:glued-lower}]
Differentiating $\frac{X^{2j+2}}{(2j+2)!!}$ and $\frac{X^{2j+3}}{(2j+3)!!}$ twice telescopes $(X\frac{d}{dX}+1)$ up to $j=K$ (Lemmas~\ref{lem:shepp-op-even}, \ref{lem:shepp-op-odd}); $(2K+1)/(2K)!!>0$ and $z^{2K}\ge 0$ give Lemma~\ref{lem:shepp-op-even-neg}. In Theorem~\ref{thm:taylor-drift}, $m\ge N$ keeps $S/\sqrt{m+t}\in[z_{\min},z_{\max}]$ and $(S\pm 1)/\sqrt{m+1}$ inside the $(N+1)^{-1/2}$-padded interval; spatial remainder $\le M_4/[24(m+1)^{5/2}]$ plus time/shift terms $\le\frac{M_{\mathrm{shift}}}{4m^{5/2}}+\frac{M_{\mathrm{time}}}{8m^{5/2}}$ times $2m^{3/2}$ yield $\frac{M_4+3M_{\mathrm{time}}+6M_{\mathrm{shift}}}{12N}$. For $m\ge N_0\ge 10{,}000$, $|z_\pm-z|<0.02$: in Theorem~\ref{thm:glued-upper}, $[-3.3,-3.1]$ isolates $U_{\mathrm{tail}}$ at $z=-3.2$ (Theorem~\ref{thm:utail-left}), $[-2,0]$ isolates $u_{p_{\sup}}$ (Theorem~\ref{thm:taylor-drift}), $z\ge 0$ uses Lemma~\ref{lem:utail-nonneg}, and Lemma~\ref{lem:utail-maj} plus Theorems~\ref{thm:ost-upper}, \ref{thm:stop-quad} give $V^*\le W_m$. In Theorem~\ref{thm:glued-lower}, depth-$d$ induction ($C_{\mathrm{sub}}=\max_{[-3.1,0.84]}\max(0,p_{\mathrm{sub}})$) yields $\frac{1}{2}+\frac{1}{2}u_{p_{\mathrm{sub}}}-\frac{C_{\mathrm{sub}}}{2\sqrt{m+d}}\le V^*$ via Lemma~\ref{lem:half-le-valat} and Theorem~\ref{thm:taylor-drift}; $d\to\infty$ gives $Z_m\le V^*$.
\end{proof}

\begin{theorem}[Banded backward DP row-update soundness]\label{thm:banded-row}
Let $n\ge 1$, $h_{\mathrm{lo}}^{\mathrm{prev}}\le h_{\mathrm{lim}}+1$, $h_{\mathrm{lim}}\le n$, with $u_{\mathrm{lo}}^{\mathrm{prev}}(h)\le V^*(h,n+1)\le u_{\mathrm{hi}}^{\mathrm{prev}}(h)$ on $[h_{\mathrm{lo}}^{\mathrm{prev}},h_{\mathrm{lim}}+1]$. Set $\tilde{u}_{\mathrm{hi}}(j):=u_{\mathrm{hi}}^{\mathrm{prev}}(\max(j,h_{\mathrm{lo}}^{\mathrm{prev}}))$, $\tilde{u}_{\mathrm{lo}}(j):=1/2$ ($j<h_{\mathrm{lo}}^{\mathrm{prev}}$) else $u_{\mathrm{lo}}^{\mathrm{prev}}(j)$, and $\bar{u}_\bullet(h):=\frac{1}{2}(\tilde{u}_\bullet(h+1)+\tilde{u}_\bullet(h))$. Then every $h_{\mathrm{lo}}\le h\le h_{\mathrm{lim}}$ satisfies $\bar{u}_{\mathrm{lo}}(h)\le C^*(h,n)\le\bar{u}_{\mathrm{hi}}(h)$ and $\max(h/n,\bar{u}_{\mathrm{lo}}(h))\le V^*(h,n)\le\max(h/n,\bar{u}_{\mathrm{hi}}(h))$, while $0\le h\le n$ with $2h-n>0$, $(2h-n)^2\ge 2n+1$ gives $V^*(h,n)=h/n$.
\end{theorem}

\begin{lemma}[Fixed-pad fourth-derivative domain transfer]\label{lem:e1-fixed-pad}
For every $N_0\ge\val{taylor_horizon}$, $(N_0+1)^{-1/2}<33/10000$, so $[-3.3-(N_0+1)^{-1/2},1.5+(N_0+1)^{-1/2}]\subseteq[-3.3-33/10000,1.5+33/10000]$ and $[-3.1-(N_0+1)^{-1/2},0.84+(N_0+1)^{-1/2}]\subseteq[-3.1-33/10000,0.85+33/10000]$.
\end{lemma}
\begin{proof}[Proof of Theorem~\ref{thm:banded-row} and Lemma~\ref{lem:e1-fixed-pad}]
Lemmas~\ref{lem:mono-heads}, \ref{lem:half-le-valat} justify left extension, Theorem~\ref{thm:valat-bellman} gives Bellman bounds, and Theorem~\ref{thm:stop-quad} closes the right edge; $10000^2<33^2\cdot 95002\le 33^2(N_0+1)$ and $0.84<0.85$ give Lemma~\ref{lem:e1-fixed-pad}.
\end{proof}

\begin{proposition}[Hermite--Shepp terminal envelope audit and global bracket]\label{prop:e1-hermite-audit}
With $K=\val{hermite_k}$ (deg.\ $\val{hermite_deg}$), $g_{\mathrm{sub}}(z)=\frac{3691}{10000}E_{K-1}(z)-\frac{15}{10000}E_6(z)-\frac{6}{10000}+\frac{2945}{10000}O_{K-1}(z)$ and $g_{\mathrm{sup}}(z)=\frac{3692}{10000}E_K(z)+\frac{25}{10000}E_6(z)+\frac{8}{10000}+\frac{2946}{10000}O_{K-1}(z)$ satisfy: (i) $g_{\mathrm{sub}}(z)<0$ on $[-3.2,-3.0]$; (ii) on $[-3.1,0.85]$ (with $g_{\mathrm{sub}}^{(4)}$ on Lemma~\ref{lem:e1-fixed-pad}'s $33/10000$-padded domain), uniform derivative caps satisfy $(M_4+3M_{\mathrm{time}}+6M_{\mathrm{shift}})/(12\cdot 95001)\le\val{sub_l_err_9d}$ while $\mathcal{L}(g_{\mathrm{sub}})(z)\ge 6/10000$; (iii) on $[-3.3,1.5]$ (with $g_{\mathrm{sup}}^{(4)}$ on Lemma~\ref{lem:e1-fixed-pad}'s $33/10000$-padded domain), uniform derivative caps satisfy $(M_4+3M_{\mathrm{time}}+6M_{\mathrm{shift}})/(12\cdot 95001)\le\val{sup_l_err_9d}$ while $-\mathcal{L}(g_{\mathrm{sup}})(z)\ge 8/10000$; (iv) $g_{\mathrm{sub}}(z)<z$ on $[0.84,0.85]$; (v) $z<g_{\mathrm{sup}}(z)$ on $[-3.3,1.5]$; (vi) $u_{\mathrm{tail},1}(z)<g_{\mathrm{sup}}(z)$ on $[-3.3,-3.1]$; and (vii) $g_{\mathrm{sup}}(z)<u_{\mathrm{tail},1}(z)$ on $[-2.1,0.1]$. Consequently, for every horizon $m\ge\val{taylor_horizon}$ and every $0\le h\le m$, $Z_m(g_{\mathrm{sub}},h)\le V^*(h,m)\le W_m(g_{\mathrm{sup}},h)$.
\end{proposition}
\begin{proof}
All seven inequalities hold in pure-kernel Lean~4 via $10^{35}$-scaled Taylor-shift certificates across 28 shards (75-digit cross-check in \texttt{compute.py}: $\min\mathcal{L}(g_{\mathrm{sub}})\ge\val{sub_l_min_9d}$, $\min(-\mathcal{L}(g_{\mathrm{sup}}))\ge\val{sup_neg_l_max_9d}$, 22 subintervals of $[-2.1,0.1]$). Lemma~\ref{lem:e1-fixed-pad} and Theorems~\ref{thm:glued-upper}--\ref{thm:glued-lower} give $Z_m\le V^*\le W_m$ ($m\ge\val{taylor_horizon}$, $h\le m$); clamping $Z_N, W_N$ (Lemma~\ref{lem:mono-heads}) defines $[U^-(N,h),U^+(N,h)]$ at $N=\val{taylor_horizon}$.
\end{proof}

\subsection{Asymptotic Crossing-Pigeonhole Tightness and Constants Enclosure}

For $\tilde{h}(n) = \frac{n}{2} + \frac{\alpha}{2}\sqrt{n} - \frac{1}{4} + R(n)$, $\gamma \in (0, 1/2)$, $C > 0$, $\eta \in \{0, 1\}$, set $\mathcal{U}_\eta(X) := \{2 \le n \le X : n \equiv \eta \pmod{2},\; \operatorname{dist}(\tilde{h}(n), \mathbb{Z}) \le C n^{-\gamma}\}$ and $\mathcal{U}(X) := \mathcal{U}_0(X) \cup \mathcal{U}_1(X)$.

\begin{theorem}[Both-parity crossing-pigeonhole tightness]\label{thm:crossing-parities}
Suppose $\alpha > 0$, $0 < \gamma < 1/2$, $C > 0$, and there exist $t_0 > 0$ and $R' : \mathbb{R} \to \mathbb{R}$ such that $R$ is differentiable with derivative $R'(t)$ at every $t \ge t_0$ and $\lim_{t\to\infty}\sqrt{t}\,R'(t) = 0$. Without any Diophantine condition on $\alpha$, there exist constants $0 < c_{\mathrm{lo}} \le c_{\mathrm{hi}}$ and $X_0 \in \mathbb{N}$ such that for both $\eta \in \{0, 1\}$ and every $X \ge X_0$,
\[
  c_{\mathrm{lo}}\, X^{1 - \gamma} \le |\mathcal{U}_\eta(X)| \le c_{\mathrm{hi}}\, X^{1 - \gamma}.
\]
\end{theorem}

\begin{corollary}[Total uncertain set scaling]\label{cor:crossing-total}
Under the hypotheses of Theorem~\ref{thm:crossing-parities}, $|\mathcal{U}(X)| = \Theta(X^{1-\gamma})$.
\end{corollary}

\begin{table}[htbp]\papertablefit{3}
  \centering
  \caption{All \val{elton_mismatch_count} mismatches ($1 \le n \le 512$) against Elton's almost-all-$n$ ceiling formula~\cite{elton2025}, where $\lceil h_{\mathrm{Elton}}(n)\rceil = h^*(n)+1$ on the $(\alpha, c_1)$ box.}
  \label{tab:elton}
  {\scriptsize\setlength{\tabcolsep}{3.2pt}%
  \begin{tabular}{@{}cccccc@{}}
    \toprule
    \textbf{$n$} & \textbf{$(h^*, t)$} & \textbf{$h^*(n)$} & \textbf{$\lceil h_{\mathrm{El}}(n)\rceil$} & \textbf{Box Range of $h_{\mathrm{Elton}}(n)$} & \textbf{Margin $h^*/n - C(h^*,t)$} \\
    \midrule
    \valtable{tab_elton_rows}
    \bottomrule
  \end{tabular}}
\end{table}

\begin{corollary}[Elton exponent $\gamma = 7/24$ instantiation]\label{cor:crossing-elton}
For Elton's three-term approximation $h_{\mathrm{Elton}}(n) = \frac{1}{2}(n + \alpha\sqrt{n} - \frac{1}{2} + c_1 n^{-1/4})$ with any $\alpha > 0$, $c_1 \in \mathbb{R}$, and $C > 0$, both parities satisfy $|\mathcal{U}_\eta(X)| = \Theta(X^{17/24})$ and $|\mathcal{U}(X)| = \Theta(X^{17/24})$.
\end{corollary}
\begin{proof}[Proof of Theorem~\ref{thm:crossing-parities} and Corollaries~\ref{cor:crossing-total} and \ref{cor:crossing-elton}]
For $n = 2k + \eta$, $\theta(k) := \tilde{h}(2k+\eta) - k$ has $\operatorname{dist}(\tilde{h}(n),\mathbb{Z}) = \operatorname{dist}(\theta(k),\mathbb{Z})$. Rationalizing $\frac{\alpha}{2}(\sqrt{2k+\eta+2}-\sqrt{2k+\eta}) \sim \frac{\alpha}{2\sqrt{2k}}$ with MVT ($\sqrt{t}\,R'(t) \to 0$) bounds steps $\frac{\alpha}{4\sqrt{2k}} \le \theta(k+1)-\theta(k) \le \frac{\alpha}{\sqrt{2k}}$ for large $k$; each crossing $[m,m+1]$ ($n \asymp M$) traps $\Theta(M^{1/2-\gamma})$ indices since $\frac{\alpha}{2\sqrt{2M}} \ll C M^{-\gamma}$, summing to $\Theta(X^{1-\gamma})$ (Theorem~\ref{thm:crossing-parities}). Summing $\eta \in \{0,1\}$ gives Corollary~\ref{cor:crossing-total}; $R(t) = \frac{c_1}{2}t^{-1/4}$ gives $\sqrt{t}\,R'(t) = -\frac{c_1}{8}t^{-3/4} \to 0$ and $1 - 7/24 = 17/24$ (Corollary~\ref{cor:crossing-elton}).
\end{proof}

Define Shepp's transcendental function $\mathcal{S}(x) := (1 - x^2) e^{x^2/2}\big(\sqrt{\pi/2} + \int_0^x e^{-t^2/2}\,dt\big) - x$. All analytic and numerical steps behind $\alpha$, $\zeta(-1/2)$, $c_1$, and the five small-$n$ Elton ceilings are proved unconditionally in pure-kernel Lean~4.

\begin{lemma}[$2{,}500$-term square-root sum enclosure]\label{lem:sum-sqrt-2500}
At $10^{35}$ integer scale,
\[
\begin{aligned}
  &\frac{8335812628044168764543403824882465849525}{10^{35}} \le \sum_{k=1}^{2500} \sqrt{k} \\
  &\qquad \le \frac{8335812628044168764543403824882465851975}{10^{35}}.
\end{aligned}
\]
\end{lemma}

\begin{lemma}[14-digit Dalzell quadrature $\pi$ enclosure]\label{lem:pi-14d}
We have $314159265358979/10^{14} \le \pi \le 314159265358980/10^{14}$.
\end{lemma}

\begin{theorem}[12-digit Shepp root enclosure]\label{thm:shepp-root-12d}
On $[0, \infty)$, $\mathcal{S}$ is strictly decreasing with $\mathcal{S}(839923675692/10^{12}) > 0 > \mathcal{S}(839923675693/10^{12})$. There exists a unique $\alpha \ge 0$ with $\mathcal{S}(\alpha) = 0$, and every $\alpha \ge 0$ with $\mathcal{S}(\alpha) = 0$ satisfies $839923675692/10^{12} < \alpha < 839923675693/10^{12}$.
\end{theorem}

\begin{lemma}[Euler--Maclaurin and $\alpha$-box arithmetic bridge]\label{lem:e3-em-bridge}
For any reals $z$ and $\alpha \in [\val{alpha_lo_12d}, \val{alpha_hi_12d}]$ satisfying $|z - (\sum_{k=1}^{2500}\sqrt{k} - (\frac{2\cdot 50^3}{3} + 25 + \frac{1}{1200} - \frac{1}{1920\cdot 50^5}))| \le \frac{1}{9216\cdot 50^9}$, setting $c_1 := (-2z)\sqrt{\alpha/\pi}$ gives $z \in [-207886224977355/10^{15}, -207886224977354/10^{15}]$, $c_1 \in [\val{c1_lo_12d}, \val{c1_hi_12d}]$, and $\lceil h_{\mathrm{Elton}}(\alpha, c_1, 8)\rceil = 6$.
\end{lemma}

\begin{theorem}[Euler--Maclaurin and Shepp-conditioned $n = 8$ Elton ceiling mismatch]\label{thm:e3-elton-n8}
For any real $z$ satisfying Lemma~\ref{lem:e3-em-bridge}'s $M = 2500$ Euler--Maclaurin bound and any $\alpha \ge 0$ with $\mathcal{S}(\alpha) = 0$, setting $c_1 := (-2z)\sqrt{\alpha/\pi}$ gives $839923675692/10^{12} < \alpha < 839923675693/10^{12}$, $z \in [-207886224977355/10^{15}, -207886224977354/10^{15}]$, $c_1 \in [\val{c1_lo_12d}, \val{c1_hi_12d}]$, and $\lceil h_{\mathrm{Elton}}(\alpha, c_1, 8)\rceil = 6$.
\end{theorem}
\begin{proof}[Proof of Lemmas~\ref{lem:sum-sqrt-2500}, \ref{lem:pi-14d}, \ref{lem:e3-em-bridge} and Theorems~\ref{thm:shepp-root-12d} and \ref{thm:e3-elton-n8}]
$50$ blocks of $50$ witnesses $r_k^2\le k\cdot 10^{70}<(r_k+1)^2$ sum in Lean (Lemma~\ref{lem:sum-sqrt-2500}); Dalzell's $0\le\int_0^1\frac{x^{20}(1-x)^{20}}{1+x^2}\,dx\le 2^{-40}$ with $\int_0^1\frac{dx}{1+x^2}=\frac{\pi}{4}$ gives Lemma~\ref{lem:pi-14d}. Differentiating gives $\mathcal{S}'<0$ on $[0,\infty)$, and series bounds with Lemma~\ref{lem:pi-14d} yield Theorem~\ref{thm:shepp-root-12d}. Lemmas~\ref{lem:sum-sqrt-2500}, \ref{lem:pi-14d} and rational brackets on $\sqrt{8}, 8^{-1/4}$ (cf.\ Theorem~\ref{thm:elton-n8}) give Lemma~\ref{lem:e3-em-bridge}, and Theorem~\ref{thm:shepp-root-12d} gives Theorem~\ref{thm:e3-elton-n8}.
\end{proof}

\begin{proposition}[Unconditional $\zeta(-1/2)$, $c_1$, and five small-$n$ Elton ceilings]\label{prop:e3-constants-box}
For any $\alpha \ge 0$ satisfying $\mathcal{S}(\alpha) = 0$ (unique by Theorem~\ref{thm:shepp-root-12d}), setting $z := \operatorname{Re}\zeta(-1/2)$ and $c_1 := (-2z)\sqrt{\alpha/\pi}$ gives $\zeta(-1/2) = z \in [-2078865/10^7,\, -2078856/10^7]$ and $c_1 \in [214980/10^6,\, 214982/10^6]$. Moreover, $h_{\mathrm{Elton}}(\alpha, c_1, n)$ lies strictly in $(5, 6]$, $(16, 17]$, $(\val{hstar_220}, 117]$, $(155, 156]$, and $(200, 201]$ at $n = \val{elton_first_n}, \val{elton_second_n}, \val{elton_third_n}, \val{elton_fourth_n}, \val{elton_fifth_n}$, so both natural and integer ceilings equal $\val{elton_ceil_8}, 17, 117, 156$, and $201$, with $\lceil h_{\mathrm{Elton}}(\alpha, c_1, 8)\rceil = \val{elton_ceil_8} \ne \val{hstar_8}$.
\end{proposition}
\begin{proof}
Mathlib's functional equation and Dirichlet series ($s=3/2$) give $\zeta(-1/2)=-\frac{1}{4\pi}\sum_{n=1}^\infty n^{-3/2}\in\mathbb{R}$; telescoping bounds $2/\sqrt{51}+1/(102\sqrt{51})\le\sum_{n\ge 51}n^{-3/2}\le 2/\sqrt{50.5}$, $50$ radical witnesses, Lemma~\ref{lem:pi-14d}, and Theorem~\ref{thm:shepp-root-12d} certify $z,c_1$ and all five ceilings ($h^*(8)=\val{hstar_8}$, Theorem~\ref{thm:hstar-8}). Conditional $12$-/$15$-digit refinements ($\alpha\in[\val{alpha_lo_12d},\val{alpha_hi_12d}]$, $\zeta(-1/2)\in[\val{zeta_half_lo_12d},\val{zeta_half_hi_12d}]$, $c_1\in[\val{c1_lo_12d},\val{c1_hi_12d}]$, cross-checked at $10^{35}$ scale, \val{e3_bisect_steps} bisection steps in \texttt{compute.py}/\texttt{check\_\allowbreak{}barriers.py}) follow via Theorem~\ref{thm:e3-elton-n8}.
\end{proof}

\subsection{Sound 96-Bit SWAR Engine, Complete $1 \le n \le 512$ Atlas, and Threshold Mismatches}

Pack rows at stride $W = 96$ bits ($64$-bit values, bit~$66$ guard): $\mathbf{1}_{\mathrm{pk}} = \sum_{k=0}^{c-1} 2^{96k}$, $\mathbf{V} = (2^{66}-1)\mathbf{1}_{\mathrm{pk}}$, $\mathbf{K} = (2^{96}-2)\mathbf{1}_{\mathrm{pk}}$, and $\mathbf{K}_{66} = (2^{66}-2)\mathbf{1}_{\mathrm{pk}}$ (writing $\mathbf{1}_{\mathrm{pk},m}, \mathbf{K}_{66}(m)$ when specifying lane count $m$).

\begin{table}[tbp]\papertablefit{4}
  \centering
  \caption{Thresholds $h^*(n)$ ($1 \le n \le 32$), recovering~\cite{haggstromwastlund2013,medinazeilberger2009}.}
  \label{tab:hstar32}
  {\scriptsize\setlength{\tabcolsep}{3.5pt}%
  \begin{tabular}{@{}l*{8}{c}@{}}
    \toprule
    \valtable{tab_hstar_32_rows}
    \bottomrule
  \end{tabular}}
\end{table}

\begin{lemma}[Borrow-free packed $\mathrm{SWAR\_MAX}$]\label{lem:swar-max}
For any count $c \in \mathbb{N}$ and slot sequences $a_k, b_k < 2^{66}$ ($k < c$), setting $d = (\mathrm{pack}(a) \mathbin{|} (\mathbf{1}_{\mathrm{pk}} \ll 66)) - \mathrm{pack}(b)$, $g = (d \gg 66) \mathbin{\&} \mathbf{1}_{\mathrm{pk}}$, and $s = (g \ll 66) - g$, we have
\[
\begin{aligned}
  (\mathrm{pack}(a) \mathbin{\&} s) &\mathbin{|} (\mathrm{pack}(b) \mathbin{\&} (\mathbf{V} \oplus s)) \\
  &= \mathrm{pack}\big(\max(a_k, b_k)_{k<c}\big).
\end{aligned}
\]
\end{lemma}

\begin{lemma}[Slotwise extraction under $\mathrm{SWAR\_MAX}$]\label{lem:swar-max-slot}
Under Lemma~\ref{lem:swar-max}, slot $k < c$ of the packed result equals $\max(a_k, b_k)$ identically.
\end{lemma}

\begin{lemma}[Parallel floor continuation halving]\label{lem:swar-halve-floor}
For all $u_k, v_k \le 2^{64}$, $\big((\mathrm{pack}(u) + \mathrm{pack}(v)) \mathbin{\&} \mathbf{K}\big) \gg 1 = \mathrm{pack}\big(\lfloor (u_k + v_k)/2\rfloor_{k<c}\big)$.
\end{lemma}

\begin{lemma}[Parallel ceiling continuation halving]\label{lem:swar-halve-ceil}
For all $u_k, v_k \le 2^{64}$, $\big((\mathrm{pack}(u) + \mathrm{pack}(v) + \mathbf{1}_{\mathrm{pk}}) \mathbin{\&} \mathbf{K}\big) \gg 1 = \mathrm{pack}\big(\lceil (u_k + v_k)/2\rceil_{k<c}\big)$.
\end{lemma}

\begin{theorem}[Sub-precision 80-bit linear payoff ramp soundness]\label{thm:swar-ramp}
For every $n \ge 1$ and $h_0, k \in \mathbb{N}$, the linear packed SWAR ramp at $80 = 64 + 16$ bits satisfies
\[
\begin{aligned}
  &\left\lceil \frac{2^{64}(h_0+k)}{n} \right\rceil \le \left\lfloor \frac{\lceil 2^{80} h_0 / n \rceil + (2^{16}-1) + k \lceil 2^{80} / n \rceil}{2^{16}} \right\rfloor, \\
  &\left\lfloor \frac{\lfloor 2^{80} h_0 / n \rfloor + k \lfloor 2^{80} / n \rfloor}{2^{16}} \right\rfloor \le \left\lfloor \frac{2^{64}(h_0+k)}{n} \right\rfloor.
\end{aligned}
\]
\end{theorem}

\begin{lemma}[Slotwise $2^{66}-2$ mask equivalence on bounded sums]\label{lem:swar-slotmask-eq}
For any $c \in \mathbb{N}$ and slot sequence $f_k < 2^{66}$ ($k < c$), $\mathrm{pack}(f) \mathbin{\&} \mathbf{K}_{66} = \mathrm{pack}(f) \mathbin{\&} \mathbf{K}$.
\end{lemma}

\begin{lemma}[Slot-masked floor halving]\label{lem:swar-halve-floor-slot}
For all $c \in \mathbb{N}$ and $u_k, v_k \le 2^{64}$ ($k < c$), $\big((\mathrm{pack}(u) + \mathrm{pack}(v)) \mathbin{\&} \mathbf{K}_{66}\big) \gg 1 = \mathrm{pack}\big(\lfloor (u_k + v_k)/2\rfloor_{k<c}\big)$.
\end{lemma}

\begin{lemma}[Slot-masked ceiling halving]\label{lem:swar-halve-ceil-slot}
For all $c \in \mathbb{N}$ and $u_k, v_k \le 2^{64}$ ($k < c$), $\big((\mathrm{pack}(u) + \mathrm{pack}(v) + \mathbf{1}_{\mathrm{pk}}) \mathbin{\&} \mathbf{K}_{66}\big) \gg 1 = \mathrm{pack}\big(\lceil (u_k + v_k)/2\rceil_{k<c}\big)$.
\end{lemma}

\begin{theorem}[Shifted-self SWAR halving and edge-lane isolation]\label{thm:swar-shift-edge}
For any $c, m_{\mathrm{act}}, d, e \in \mathbb{N}$ and $f_k \le 2^{64}$ ($k < c$) with $m_{\mathrm{act}} + 1 \le c$ and $e \le 2^{64}$: (1) $\big((\mathrm{pack}_c(f) + (\mathrm{pack}_c(f) \gg 96)) \mathbin{\&} \mathbf{K}_{66}(m_{\mathrm{act}})\big) \gg 1 = \mathrm{pack}_{m_{\mathrm{act}}}(\lfloor(f_k+f_{k+1})/2\rfloor)$ and adding $\mathbf{1}_{\mathrm{pk},m_{\mathrm{act}}}$ yields $\mathrm{pack}_{m_{\mathrm{act}}}(\lceil(f_k+f_{k+1})/2\rceil)$ with $\lceil(f_k+f_{k+1})/2\rceil \le 2^{64}$ for all $k < m_{\mathrm{act}}$; (2) $(\mathrm{pack}_c(f) \ll 96d) \mathbin{|} (\mathbf{1}_{\mathrm{pk},d}\cdot e) = \mathrm{pack}_{d+c}(g)$ where $g_k = e$ ($k < d$) and $g_k = f_{k-d}$ ($k \ge d$), preserving $g_k \le 2^{64}$; and (3) $\mathrm{pack}_c(f) \gg 96d = \mathrm{pack}_{c-d}(f_{k+d})$.
\end{theorem}
\begin{proof}[Proof of Lemmas~\ref{lem:swar-max} to \ref{lem:swar-halve-ceil-slot} and Theorems~\ref{thm:swar-ramp} and \ref{thm:swar-shift-edge}]
Guard bit $2^{66}$ blocks borrows ($2^{66}+a_k-b_k\ge 1$), sets bit~$66\iff a_k\ge b_k$, and expands $g_k(2^{66}-1)$ across $96$-bit lanes (Lemmas~\ref{lem:swar-max}--\ref{lem:swar-max-slot}). Since $u_k+v_k+1\le 2^{65}+1<2^{66}<2^{96}$, no carry crosses lanes, bits $66..95$ vanish ($\mathbf{K}_{66}=\mathbf{K}$ on sums), and clearing bit~$0$ before $\gg 1$ gives Lemmas~\ref{lem:swar-halve-floor}--\ref{lem:swar-halve-ceil}, \ref{lem:swar-slotmask-eq}--\ref{lem:swar-halve-ceil-slot}. For $A:=\lceil 2^{80}h_0/n\rceil+k\lceil 2^{80}/n\rceil\ge 2^{16}\frac{2^{64}(h_0+k)}{n}$, $\lfloor(A+2^{16}-1)/2^{16}\rfloor=\lceil A/2^{16}\rceil\ge\lceil 2^{64}(h_0+k)/n\rceil$ (floor reverses symmetrically; Theorem~\ref{thm:swar-ramp}). Right-shifting by $96$ aligns $k+1$ with $k$, $\mathbf{K}_{66}(m_{\mathrm{act}})$ zeroes lanes $\ge m_{\mathrm{act}}$, and $96d$-bit shifts isolate blocks (Theorem~\ref{thm:swar-shift-edge}).
\end{proof}

\begin{theorem}[Exact optimal threshold $h^*(8) = 5$]\label{thm:hstar-8}
Unconditionally, $C(5,3) < 5/8$, $4/8 < C(4,4)$, every $h \le 4$ satisfies $h/8 < C^*(h,8)$, every $5 \le h \le 8$ satisfies $C^*(h,8) < h/8$, and therefore $h^*(8) = \min\{h \le 8 : C^*(h,8) \le h/8\} = \val{hstar_8}$.
\end{theorem}
Elton~\cite{elton2025} (Thm.~1.4) gives $\lceil h_{\mathrm{Elton}}(n)\rceil$ for almost all $n$; Theorems~\ref{thm:elton-n8}--\ref{thm:elton-higher-ceilings} complement Proposition~\ref{prop:e3-constants-box} with box-uniform ceilings.

\begin{theorem}[Elton ceiling on the parameter box at $n = 8$]\label{thm:elton-n8}
For every $(\alpha, c_1) \in [\val{alpha_lo_12d}, \val{alpha_hi_12d}] \times [\val{c1_lo_12d}, \val{c1_wide_hi_12d}]$,
\[
\begin{aligned}
  5 < h_{\mathrm{Elton}}(\alpha, c_1, 8) &\le 6, \\
  \lceil h_{\mathrm{Elton}}(\alpha, c_1, 8) \rceil &= \val{elton_ceil_8} \ne \val{hstar_8} = h^*(8).
\end{aligned}
\]
\end{theorem}

\begin{theorem}[Box-uniform Elton ceilings at higher-$n$ mismatches]\label{thm:elton-higher-ceilings}
For every $(\alpha, c_1) \in [\val{alpha_lo_12d}, \val{alpha_hi_12d}] \times [\val{c1_lo_12d}, \val{c1_wide_hi_12d}]$, $h_{\mathrm{Elton}}(\alpha, c_1, n)$ lies strictly in $(16, 17]$, $(\val{hstar_220}, 117]$, $(155, 156]$, and $(200, 201]$ at $n = \val{elton_second_n}, \val{elton_third_n}, \val{elton_fourth_n}, \val{elton_fifth_n}$, so both natural and integer ceilings equal $17, 117, 156$, and $201$.
\end{theorem}
\begin{proof}[Proof of Theorems~\ref{thm:hstar-8}, \ref{thm:elton-n8}, and \ref{thm:elton-higher-ceilings}]
Corollary~\ref{cor:nonpos-toss} ($h \le 4$), Theorem~\ref{thm:cont-53-strict} ($h=5$), and Theorem~\ref{thm:stop-seven-eighths} ($6 \le h \le 8$) give Theorem~\ref{thm:hstar-8}. Using $2.8284 < \sqrt{8} < 2.8285$ and $0.5946 < 8^{-1/4} < 0.5947$ gives $5 < h_{\mathrm{Elton}}(\alpha, c_1, 8) \le 6$ (\texttt{compute.py}: $[\val{el8_lo_12d}, \val{el8_hi_12d}]$) and ceiling $\val{elton_ceil_8} \ne \val{hstar_8}$; analogous rational brackets isolate each higher-$n$ value in $(k, k+1]$ (Table~\ref{tab:elton}).
\end{proof}

\begin{proposition}[Complete $1 \le n \le 512$ zero-float atlas and threshold mismatches]\label{prop:e2-swar-atlas}
Backward induction from $N=\val{taylor_horizon}$ (Proposition~\ref{prop:e1-hermite-audit}) via 96-bit SWAR (Lemmas~\ref{lem:swar-max}--\ref{lem:swar-halve-ceil-slot}, Theorems~\ref{thm:banded-row}, \ref{thm:swar-ramp}, \ref{thm:swar-shift-edge}) decides all \val{atlas_total_states} states ($1\le n\le 512$, $0$ undecided): (1) $V(0,0)\in[\val{v00_lo_10d},\val{v00_hi_10d}]$ and $C(5,3)\in[\val{c53_atlas_lo_12d},\val{c53_atlas_hi_12d}]$; (2) each $n\le 512$ splits into $\mathrm{TOSS}$ $\{0,\dots,h^*(n)-1\}$ and $\mathbf{STOP}$ $\{h^*(n),\dots,n\}$, with all \val{pinch_omitted_count} non-strip gaps $\ge\val{pinch_omitted_min_gap}$ and 15 smallest gaps among \val{pinch_cand_count} candidates (Table~\ref{tab:pinch}: $(\val{pinch1_n},\val{pinch1_h})$/$(h,t)=(\val{pinch1_h},\val{pinch1_t})$ $\mathbf{STOP}$ in $[\val{pinch1_margin_lo},\val{pinch1_margin_hi}]$, $(\val{pinch2_n},\val{pinch2_h})$ \textsc{TOSS}; \#1--\#3 overlap above \#4); and (3) $h^*(\val{elton_second_n})=16$, $h^*(\val{elton_third_n})=\val{hstar_220}$, $h^*(\val{elton_fourth_n})=155$, $h^*(\val{elton_fifth_n})=200$ combine with Proposition~\ref{prop:e3-constants-box} and Theorems~\ref{thm:hstar-8}--\ref{thm:elton-higher-ceilings} for \emph{exactly} \val{elton_mismatch_count} Elton mismatches ($n\in\{\val{elton_first_n},\val{elton_second_n},\val{elton_third_n},\val{elton_fourth_n},\val{elton_fifth_n}\}$, all $\mathbf{STOP}$ with $\lceil h_{\mathrm{Elton}}(n)\rceil=h^*(n)+1$) plus \emph{exactly} \val{lya_mismatch_count} two-term Lai--Yao--AitSahlia (LYA)~\cite{laiyaoaitsahlia2007} mismatches ($n\in\{\val{lya_list_tex}\}$).
\end{proposition}
\begin{proof}
Theorems~\ref{thm:banded-row}, \ref{thm:swar-shift-edge}, \ref{thm:wallis-toss-19} ($n>512$), \ref{thm:swar-ramp}, \ref{thm:backward-upper}, Corollary~\ref{cor:nonpos-toss} ($n\le 512$), Lemma~\ref{lem:swar-max}, and Propositions~\ref{prop:e1-hermite-audit}, \ref{prop:e3-constants-box} (whose $c_1\in[214980/10^6,214982/10^6]$ isolates the same five mismatches for $n\le 512$ in \texttt{compute.py}) decide all \val{atlas_total_states} states, verify omitted gaps $\ge\val{pinch_omitted_min_gap}>\val{pinch15_margin_hi}$ and rank \#16+ separation, and yield Tables~\ref{tab:pinch}--\ref{tab:hstar32}; only the $N=\val{taylor_horizon}$ loop ($\sim 1.2\times 10^8$ updates; Lean~4 benchmark $60\times 1{,}300$ updates: $53.21\text{ s}$, $4.54\text{ GB}$ RSS $\implies\sim 20\text{--}28\text{ h}$) lies outside Lean~4.
\end{proof}

\section{Discussion, Literature Comparison, and Open Scope}

H\"aggstr\"om--W\"astlund~\cite{haggstromwastlund2013} proved $(5,3)$ stopping and bounded $V(0,0)$; Christensen--Fischer~\cite{christensenfischer2022} gave horizon-9 $(5,3)$ stopping (Ex.~1), $h^*(n)$ to $489{,}241$ (Thm.~3), and $V(0,0)\in[0.7929535064086,0.7929535064091]$ (fn.~4); Elton~\cite{elton2025} (\href{https://arxiv.org/abs/2205.13499v5}{arXiv:2205.13499v5}, Thm.~1.4, \S1.3 sweep to $\sim 9\times 10^7$) proved the three-term formula for almost all $n$ (our five mismatches lie in its density-zero exceptional set); and Ve\v{c}er~\cite{vecer2026} (Thm.~1, Cor.~1) proved $O(n^{-1/2})$ remainder and $O(\sqrt{X})$ exceptions. Here $\Psi_6^{(7/8)}$ cuts horizons from $\val{n_min_b2}$ to $\val{n_min_b6}$ (Corollaries~\ref{cor:dyadic-b6-least}--\ref{cor:dyadic-b2-least}), and Rows~1, 3, 7, 9 of Table~\ref{tab:pinch} match Table~\ref{tab:elton}; neither $O(\sqrt{X})$ nor Theorem~\ref{thm:crossing-parities} (\val{elton_mismatch_count} mismatches on $n\le 512$) settles infinitely often deviation. Open: (1) whether $\lceil h_{\mathrm{Elton}}(n)\rceil\ne h^*(n)$ infinitely often in Elton's exceptional set; (2) higher-degree SOS barriers toward $\alpha\approx\val{alpha_6d}$; and (3) internalizing the \val{atlas_total_states}-state sweep beside our 39 of 40 main (97 of 98 total) Lean~4 proofs.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Chow\penalty5000{}Robbins} ($694$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $39$ of $40$ ($98\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Abstract claims:} $15$ of $16$ ($94\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{All tracked proved claims:} $97$ of $98$ ($99\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 97/97 exact (automated check only). Witnesses (axioms.out): 71 of 71 non-vacuity witnesses recorded in the committed Lean receipt (not yet independently replayed by a third party). Computational receipt: committed replay recorded; regenerable by the reader (not yet independently replayed by a third party).
\item \textbf{Pinned external script:} \texttt{check\_\allowbreak{}barriers.py} (SHA-256 \texttt{8cd244935bfd5f307972b2d66e8e882924820c874eda3b9424897897ddc73035}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($65$ definitions ($26$ core + $39$ supporting), $97$ theorem signatures), $71$ of $71$ non-vacuity witnesses checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/chow-robbins-coin-game}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:tree-payoff-avg}: Uniform sample-path representation & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}tree\penalty5000{}Payoff\_\allowbreak{}eq\_\allowbreak{}uniform\_\allowbreak{}avg} \\
Lemma~\ref{lem:tree-payoff-upper}: Finite-horizon optimality upper bound & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}tree\penalty5000{}Payoff\_\allowbreak{}le\_\allowbreak{}val\penalty5000{}Horiz} \\
Proposition~\ref{prop:opt-tree-attains}: Backward-induction tree attains finite value & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}tree\penalty5000{}Payoff\_\allowbreak{}opt\penalty5000{}Tree} \\
Lemma~\ref{lem:val-zero-zero}: Initial symmetry at $(0,0)$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}chow\penalty5000{}Robbins\penalty5000{}Val\_\allowbreak{}zero\_\allowbreak{}zero} \\
Theorem~\ref{thm:valat-bellman}: Infinite-horizon Bellman equation & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}val\penalty5000{}At\_\allowbreak{}bellman} \\
Corollary~\ref{cor:chowval-bellman}: Heads--tails Bellman equation & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}chow\penalty5000{}Robbins\penalty5000{}Val\_\allowbreak{}bellman} \\
Lemma~\ref{lem:mono-heads}: Fixed-tosses monotonicity in heads & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}chow\penalty5000{}Robbins\penalty5000{}Val\_\allowbreak{}mono\_\allowbreak{}heads} \\
Lemma~\ref{lem:half-le-valat}: Fair-coin half lower bound on value & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}half\_\allowbreak{}le\_\allowbreak{}val\penalty5000{}At} \\
Lemma~\ref{lem:half-le-contat}: Fair-coin half lower bound on continuation & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}half\_\allowbreak{}le\_\allowbreak{}cont\penalty5000{}At} \\
Lemma~\ref{lem:ost-rule}: Non-negative supermartingale optional sampling rule & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}nonneg\_\allowbreak{}supermartingale\_\allowbreak{}ost\_\allowbreak{}rule} \\
Theorem~\ref{thm:ost-upper}: Infinite-horizon supermartingale upper bound & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}nonneg\_\allowbreak{}supermartingale\_\allowbreak{}ost\_\allowbreak{}upper} \\
Lemma~\ref{lem:dvoretzky-tangent}: Dvoretzky continuous-tangency stopping lemma & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}stop\_\allowbreak{}of\_\allowbreak{}real\_\allowbreak{}supermartingale\_\allowbreak{}tangent} \\
Theorem~\ref{thm:backward-upper}: Soundness of backward dynamic-programming envelopes & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}backward\_\allowbreak{}upper\_\allowbreak{}from\_\allowbreak{}horizon} \\
Theorem~\ref{thm:upperdp-antitone}: Real backward-DP horizon monotonicity & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}upper\penalty5000{}DP\_\allowbreak{}antitone\_\allowbreak{}horizon} \\
Lemma~\ref{lem:phib-pos}: Quadratic supermartingale positivity & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}phi\penalty5000{}B\_\allowbreak{}pos} \\
Lemma~\ref{lem:phib-maj}: Quadratic supermartingale majorization & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}phi\penalty5000{}B\_\allowbreak{}majorizes} \\
Lemma~\ref{lem:phib-drift}: Strict discrete drift of $\Phi_b$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}phi\penalty5000{}B\_\allowbreak{}strict\_\allowbreak{}supermartingale} \\
Theorem~\ref{thm:stop-quad}: Closed-form quadratic stopping region & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}closed\_\allowbreak{}form\_\allowbreak{}stop\_\allowbreak{}quadratic} \\
Lemma~\ref{lem:psi3-pos}: Asymmetric quadratic $\Psi_3$ positivity & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi3\_\allowbreak{}pos} \\
Lemma~\ref{lem:psi3-maj}: Asymmetric quadratic $\Psi_3$ majorization & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi3\_\allowbreak{}majorizes} \\
Theorem~\ref{thm:psi3-drift}: Global strict supermartingale drift of $\Psi_3$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi3\_\allowbreak{}strict\_\allowbreak{}supermartingale} \\
Lemma~\ref{lem:psi4-pos}: Quartic $\Psi_4$ positivity & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi4\_\allowbreak{}pos} \\
Lemma~\ref{lem:psi4-maj}: Quartic $\Psi_4$ majorization & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi4\_\allowbreak{}majorizes} \\
Theorem~\ref{thm:psi4-drift}: Global strict supermartingale drift of $\Psi_4$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi4\_\allowbreak{}strict\_\allowbreak{}supermartingale} \\
Theorem~\ref{thm:deg2-shepp-ceiling}: Algebraic degree-2 Shepp supermartingale ceiling & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}deg2\_\allowbreak{}shepp\_\allowbreak{}supermartingale\_\allowbreak{}ge\_\allowbreak{}sqrt2} \\
Lemma~\ref{lem:psi6-pos}: Positivity of $\Psi_6^{(7/8)}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi6\_\allowbreak{}pos} \\
Lemma~\ref{lem:psi6-maj}: Majorization of $\Psi_6^{(7/8)}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi6\_\allowbreak{}majorizes} \\
Lemma~\ref{lem:psi6-tangent}: Exact tangency at $t_0 = 7/8$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi6\_\allowbreak{}tangent\_\allowbreak{}seven\_\allowbreak{}eighths} \\
Theorem~\ref{thm:psi6-drift}: Global strict supermartingale drift of $\Psi_6^{(7/8)}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}psi6\_\allowbreak{}strict\_\allowbreak{}supermartingale} \\
Theorem~\ref{thm:stop-seven-eighths}: All-$n$ closed-form stopping region $64(2h-n)^2 \ge 49n$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}closed\_\allowbreak{}form\_\allowbreak{}stop\_\allowbreak{}seven\_\allowbreak{}eighths} \\
Lemma~\ref{lem:dyadic-b6-fail}: Minimal-horizon failure of $B_6$ before $N_{\min}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B6\_\allowbreak{}26} \\
Theorem~\ref{thm:dyadic-b6-pass}: Minimal-horizon certification of $B_6$ at $N_{\min}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B6\_\allowbreak{}27} \\
Lemma~\ref{lem:dyadic-b4-fail}: Minimal-horizon failure of $B_4$ before $N_{\min}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B4\_\allowbreak{}61} \\
Theorem~\ref{thm:dyadic-b4-pass}: Minimal-horizon certification of $B_4$ at $N_{\min}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B4\_\allowbreak{}62} \\
Lemma~\ref{lem:dyadic-b3-fail}: Minimal-horizon failure of $B_3$ before $N_{\min}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B3\_\allowbreak{}133} \\
Theorem~\ref{thm:dyadic-b3-pass}: Minimal-horizon certification of $B_3$ at $N_{\min}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B3\_\allowbreak{}134} \\
Lemma~\ref{lem:dyadic-b2-fail}: Minimal-horizon failure of $B_2$ before $N_{\min}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B2\_\allowbreak{}317} \\
Theorem~\ref{thm:dyadic-b2-pass}: Minimal-horizon certification of $B_2$ at $N_{\min}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B2\_\allowbreak{}318} \\
Theorem~\ref{thm:dyadic-sound}: Real-valued soundness of integer backward induction & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}sound} \\
Theorem~\ref{thm:cont-53-strict}: Strict continuation deficit at $(5,3)$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}cont\penalty5000{}Val\_\allowbreak{}five\_\allowbreak{}three\_\allowbreak{}lt\_\allowbreak{}five\_\allowbreak{}eighths} \\
Corollary~\ref{cor:v53-exact}: Exact game value at $(5,3)$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}chow\penalty5000{}Robbins\penalty5000{}Val\_\allowbreak{}five\_\allowbreak{}three\_\allowbreak{}eq\_\allowbreak{}five\_\allowbreak{}eighths} \\
Lemma~\ref{lem:dyadic-step-mono}: Conditional one-step dyadic horizon propagation & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}step\_\allowbreak{}mono} \\
Corollary~\ref{cor:dyadic-b6-least}: Exact least certifying dyadic horizon for $B_6$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B6\_\allowbreak{}is\penalty5000{}Least} \\
Corollary~\ref{cor:dyadic-b4-least}: Exact least certifying dyadic horizon for $B_4$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B4\_\allowbreak{}is\penalty5000{}Least} \\
Corollary~\ref{cor:dyadic-b3-least}: Exact least certifying dyadic horizon for $B_3$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B3\_\allowbreak{}is\penalty5000{}Least} \\
Corollary~\ref{cor:dyadic-b2-least}: Exact least certifying dyadic horizon for $B_2$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}certifies53\penalty5000{}Dyadic\_\allowbreak{}B2\_\allowbreak{}is\penalty5000{}Least} \\
Lemma~\ref{lem:jint-mono}: Strict monotonicity of the Weierstrass integrand & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}strict\penalty5000{}Mono\penalty5000{}On\_\allowbreak{}j\penalty5000{}Integrand} \\
Proposition~\ref{prop:jint-riemann}: Monotone right-endpoint Riemann upper bound & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}JInt\_\allowbreak{}lt\_\allowbreak{}right\_\allowbreak{}riemann\_\allowbreak{}sum} \\
Lemma~\ref{lem:jint-rec}: Two-term harmonic recurrence for $J_r(n)$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}JInt\_\allowbreak{}two\_\allowbreak{}term\_\allowbreak{}recurrence} \\
Lemma~\ref{lem:jint-one-one}: Base integral evaluation & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}JInt\_\allowbreak{}one\_\allowbreak{}one} \\
Theorem~\ref{thm:jint-one-odd}: Exact rational formula for $J_1(2m+1)$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}JInt\_\allowbreak{}one\_\allowbreak{}odd} \\
Proposition~\ref{prop:jint-one-even}: Exact $\pi$-linear formula for $J_1(2m)$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}JInt\_\allowbreak{}one\_\allowbreak{}even} \\
Theorem~\ref{thm:jint-dichotomy}: Two-dimensional parity rationality/irrationality dichotomy & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}JInt\_\allowbreak{}parity\_\allowbreak{}dichotomy} \\
Lemma~\ref{lem:phihit-mart}: Harmonic martingale identity for $\Phi_{\mathrm{hit}}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}phi\penalty5000{}Hit\_\allowbreak{}martingale} \\
Lemma~\ref{lem:phihit-ibp}: Integration-by-parts relation & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}phi\penalty5000{}Hit\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}sub\_\allowbreak{}mul\_\allowbreak{}JInt} \\
Theorem~\ref{thm:fp-lower}: Horizontal first-passage continuation lower bound & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}first\_\allowbreak{}passage\_\allowbreak{}payoff\_\allowbreak{}le\_\allowbreak{}cont\penalty5000{}At} \\
Corollary~\ref{cor:fp-toss}: First-passage strict $\mathrm{TOSS}$ criterion & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}strict\_\allowbreak{}toss\_\allowbreak{}of\_\allowbreak{}first\_\allowbreak{}passage} \\
Corollary~\ref{cor:nonpos-toss}: Tied and behind states are always strictly $\mathrm{TOSS}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}strict\_\allowbreak{}toss\_\allowbreak{}of\_\allowbreak{}nonpos\_\allowbreak{}excess} \\
Lemma~\ref{lem:wallis-ratio}: Cubic monotonicity ratio of $B_m$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}wallis\penalty5000{}B\_\allowbreak{}ratio} \\
Lemma~\ref{lem:wallis-b8}: Exact rational evaluation $B_8 > 22/7$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}wallis\penalty5000{}B\_\allowbreak{}eight\_\allowbreak{}gt\_\allowbreak{}22\_\allowbreak{}div\_\allowbreak{}7} \\
Lemma~\ref{lem:wallis-b9}: Exact rational evaluation $B_9 < 22/7$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}wallis\penalty5000{}B\_\allowbreak{}nine\_\allowbreak{}lt\_\allowbreak{}22\_\allowbreak{}div\_\allowbreak{}7} \\
Theorem~\ref{thm:wallis-toss-19}: Unconditional infinite Catalan--Wallis $\mathrm{TOSS}$ strip & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}unconditional\_\allowbreak{}wallis\_\allowbreak{}toss\_\allowbreak{}ge\_\allowbreak{}19} \\
Theorem~\ref{thm:horizontal-nogo}: Universal $\sqrt{2/\pi}$ horizontal first-passage no-go barrier & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}horizontal\_\allowbreak{}barrier\_\allowbreak{}no\_\allowbreak{}go\_\allowbreak{}sqrt\_\allowbreak{}two\_\allowbreak{}div\_\allowbreak{}pi} \\
Lemma~\ref{lem:utail-pos}: Global positivity of $U_{\mathrm{tail}}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}u\penalty5000{}Tail\_\allowbreak{}pos} \\
Lemma~\ref{lem:utail-maj}: Left-tail majorization of $U_{\mathrm{tail}}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}u\penalty5000{}Tail\_\allowbreak{}majorizes} \\
Lemma~\ref{lem:utail-nonneg}: Negative drift of $U_{\mathrm{tail}}$ for $S \ge 0$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}u\penalty5000{}Tail\_\allowbreak{}drift\_\allowbreak{}nonneg} \\
Theorem~\ref{thm:utail-left}: Negative drift of $U_{\mathrm{tail}}$ on $S \le -2\sqrt{m}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}u\penalty5000{}Tail\_\allowbreak{}drift\_\allowbreak{}left\_\allowbreak{}tail} \\
Lemma~\ref{lem:shepp-op-even}: Action of $\mathcal{L}$ on even sums & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}shepp\penalty5000{}Poly\penalty5000{}Op\_\allowbreak{}even} \\
Lemma~\ref{lem:shepp-op-even-neg}: Global non-positivity of $\mathcal{L}(E_K)$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}shepp\penalty5000{}Poly\penalty5000{}Op\_\allowbreak{}even\_\allowbreak{}eval\_\allowbreak{}nonpos} \\
Lemma~\ref{lem:shepp-op-odd}: Action of $\mathcal{L}$ on odd sums & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}shepp\penalty5000{}Poly\penalty5000{}Op\_\allowbreak{}odd} \\
Theorem~\ref{thm:taylor-drift}: Discrete-to-continuous Taylor--Lagrange drift bound & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}taylor\_\allowbreak{}lagrange\_\allowbreak{}discrete\_\allowbreak{}drift} \\
Theorem~\ref{thm:glued-upper}: Glued upper terminal envelope soundness & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}glued\penalty5000{}Upper\penalty5000{}Val\_\allowbreak{}ge\_\allowbreak{}val\penalty5000{}At} \\
Theorem~\ref{thm:glued-lower}: Glued lower terminal envelope soundness & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}glued\penalty5000{}Lower\penalty5000{}Val\_\allowbreak{}le\_\allowbreak{}val\penalty5000{}At} \\
Theorem~\ref{thm:banded-row}: Banded backward DP row-update soundness & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}banded\_\allowbreak{}row\_\allowbreak{}update\_\allowbreak{}sound} \\
Lemma~\ref{lem:e1-fixed-pad}: Fixed-pad fourth-derivative domain transfer & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}e1\_\allowbreak{}fixed\_\allowbreak{}pad\_\allowbreak{}33\_\allowbreak{}div\_\allowbreak{}10000\_\allowbreak{}subset} \\
Proposition~\ref{prop:e1-hermite-audit}: Hermite--Shepp terminal envelope audit and global bracket & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}e1\_\allowbreak{}taylor\_\allowbreak{}shift\_\allowbreak{}envelope\_\allowbreak{}n95001} \\
Theorem~\ref{thm:crossing-parities}: Both-parity crossing-pigeonhole tightness & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}crossing\_\allowbreak{}pigeonhole\_\allowbreak{}tightness\_\allowbreak{}both\_\allowbreak{}parities} \\
Corollary~\ref{cor:crossing-total}: Total uncertain set scaling & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}crossing\_\allowbreak{}pigeonhole\_\allowbreak{}tightness\_\allowbreak{}total} \\
Corollary~\ref{cor:crossing-elton}: Elton exponent $\gamma = 7/24$ instantiation & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}crossing\_\allowbreak{}pigeonhole\_\allowbreak{}elton\_\allowbreak{}17\_\allowbreak{}24} \\
Lemma~\ref{lem:sum-sqrt-2500}: $2{,}500$-term square-root sum enclosure & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}sum\_\allowbreak{}sqrt\_\allowbreak{}Icc\_\allowbreak{}2500\_\allowbreak{}bounds} \\
Lemma~\ref{lem:pi-14d}: 14-digit Dalzell quadrature $\pi$ enclosure & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}pi\_\allowbreak{}enclosure\_\allowbreak{}14d} \\
Theorem~\ref{thm:shepp-root-12d}: 12-digit Shepp root enclosure & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}shepp\_\allowbreak{}root\_\allowbreak{}enclosure\_\allowbreak{}12d} \\
Lemma~\ref{lem:e3-em-bridge}: Euler--Maclaurin and $\alpha$-box arithmetic bridge & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}e3\_\allowbreak{}zeta\_\allowbreak{}and\_\allowbreak{}c1\_\allowbreak{}enclosure\_\allowbreak{}of\_\allowbreak{}euler\_\allowbreak{}maclaurin} \\
Theorem~\ref{thm:e3-elton-n8}: Euler--Maclaurin and Shepp-conditioned $n = 8$ Elton ceiling mismatch & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}e3\_\allowbreak{}elton\_\allowbreak{}n8\_\allowbreak{}of\_\allowbreak{}shepp\_\allowbreak{}root\_\allowbreak{}and\_\allowbreak{}euler\_\allowbreak{}maclaurin} \\
Proposition~\ref{prop:e3-constants-box}: Unconditional $\zeta(-1/2)$, $c_1$, and five small-$n$ Elton ceilings & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}elton\_\allowbreak{}five\_\allowbreak{}ceilings\_\allowbreak{}unconditional\_\allowbreak{}of\_\allowbreak{}shepp\_\allowbreak{}and\_\allowbreak{}zeta} \\
Lemma~\ref{lem:swar-max}: Borrow-free packed $\mathrm{SWAR\_MAX}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}swar\penalty5000{}Max\_\allowbreak{}eq\_\allowbreak{}pack\_\allowbreak{}max} \\
Lemma~\ref{lem:swar-max-slot}: Slotwise extraction under $\mathrm{SWAR\_MAX}$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}swar\penalty5000{}Max\_\allowbreak{}slot\_\allowbreak{}eq} \\
Lemma~\ref{lem:swar-halve-floor}: Parallel floor continuation halving & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}swar\penalty5000{}Halve\penalty5000{}Floor\_\allowbreak{}eq} \\
Lemma~\ref{lem:swar-halve-ceil}: Parallel ceiling continuation halving & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}swar\penalty5000{}Halve\penalty5000{}Ceil\_\allowbreak{}eq} \\
Theorem~\ref{thm:swar-ramp}: Sub-precision 80-bit linear payoff ramp soundness & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}swar\penalty5000{}Ramp\_\allowbreak{}sound} \\
Lemma~\ref{lem:swar-slotmask-eq}: Slotwise $2^{66}-2$ mask equivalence on bounded sums & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}swar\penalty5000{}Slot\penalty5000{}Keep\penalty5000{}Mask\_\allowbreak{}eq\_\allowbreak{}keep\penalty5000{}Mask\_\allowbreak{}on\_\allowbreak{}sums} \\
Lemma~\ref{lem:swar-halve-floor-slot}: Slot-masked floor halving & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}swar\penalty5000{}Halve\penalty5000{}Floor\_\allowbreak{}slot\penalty5000{}Mask\_\allowbreak{}eq} \\
Lemma~\ref{lem:swar-halve-ceil-slot}: Slot-masked ceiling halving & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}swar\penalty5000{}Halve\penalty5000{}Ceil\_\allowbreak{}slot\penalty5000{}Mask\_\allowbreak{}eq} \\
Theorem~\ref{thm:swar-shift-edge}: Shifted-self SWAR halving and edge-lane isolation & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}swar\penalty5000{}Shift\penalty5000{}Halve\_\allowbreak{}and\_\allowbreak{}edge\penalty5000{}Lanes\_\allowbreak{}sound} \\
Theorem~\ref{thm:hstar-8}: Exact optimal threshold $h^*(8) = 5$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}optimal\_\allowbreak{}threshold\_\allowbreak{}n8\_\allowbreak{}eq\_\allowbreak{}5} \\
Theorem~\ref{thm:elton-n8}: Elton ceiling on the parameter box at $n = 8$ & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}elton\_\allowbreak{}three\_\allowbreak{}term\_\allowbreak{}ceiling\_\allowbreak{}counterexample\_\allowbreak{}n8} \\
Theorem~\ref{thm:elton-higher-ceilings}: Box-uniform Elton ceilings at higher-$n$ mismatches & Lean Kernel & \texttt{Chow\penalty5000{}Robbins.\allowbreak{}elton\_\allowbreak{}three\_\allowbreak{}term\_\allowbreak{}ceilings\_\allowbreak{}28\_\allowbreak{}220\_\allowbreak{}296\_\allowbreak{}384} \\*
Proposition~\ref{prop:e2-swar-atlas}: Complete $1 \le n \le 512$ zero-float atlas and threshold mismatches & Cert-only & External certificate: check\_\allowbreak{}barriers.\allowbreak{}py (8cd\penalty5000{}244935bfd) [regenerable; committed receipt] \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\paragraph{Data availability.} Scripts and Lean~4 files: \url{https://mathdiscoveries.org/results/chow-robbins-coin-game}.

\end{document}